\documentclass[preprint,11pt,number,sort&compress]{elsarticle}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem,tikz}
\usepackage{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\journal{Discrete Mathematics}
\hypersetup{pdftitle={The F\"uredi\textendash Kim conjecture and eventual periodicity of cycle saturation numbers},
  pdfauthor={Xuanyu Cao, Qiankun Liu and Chunxiang Wang},
  pdfkeywords={graph saturation, cycles, extremal graphs, eventual periodicity}}

\newtheorem{theorem}{Theorem}
\newtheorem*{conjecture}{Conjecture}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\DeclareMathOperator{\sat}{sat}
\DeclareMathOperator{\dist}{dist}

\newcommand{\La}{\mathcal L}
\newcommand{\W}[1]{\mathrm{#1}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\proc}[1]{\textsc{#1}}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=*}
\begin{document}
\begin{frontmatter}

\title{The F\"uredi--Kim conjecture and\\
eventual periodicity of cycle saturation numbers}
\author[ccnu]{Xuanyu Cao}
\ead{2025112111@mails.ccnu.edu.cn}
\author[um]{Qiankun Liu}
\ead{qliu5@go.olemiss.edu}
\author[lab]{Chunxiang Wang\corref{cor}}
\ead{wcxiang@mail.ccnu.edu.cn}
\cortext[cor]{Corresponding author.}

\affiliation[ccnu]{organization={School of Mathematics and Statistics, Central China Normal University},
  addressline={152 Luoyu Road}, city={Wuhan}, postcode={430079}, country={China}}
\affiliation[um]{organization={Department of Mathematics, University of Mississippi},
  city={Oxford}, state={MS~38677}, country={USA}}
\affiliation[lab]{organization={School of Mathematics and Statistics, Hubei Key Laboratory of Mathematical Sciences, Central China Normal University},
  addressline={152 Luoyu Road}, city={Wuhan}, postcode={430079}, country={China}}

\begin{abstract}
A graph is $C_k$-saturated if it has no cycle of length $k$ and adding any missing edge creates one. Let $\sat(n,C_k)$ denote the minimum number of edges in such a graph on $n$ vertices.
We prove the conjecture of F\"uredi and Kim that
\(
\sat(n,C_k)=\frac{k-3}{k-4}\,n+O(k^2)
\)
uniformly for $k\ge8$ and $n\ge1$.
Moreover, for each fixed $k\ge8$ and all sufficiently large $n$,
\(
\sat(n+k-4,C_k)=\sat(n,C_k)+k-3.
\)
Thus the error term has least eventual period $k-4$.
Both results follow from a reduction to a bounded family of extremal graphs in each residue class.
The proof is combinatorial for $k\ge15$ and uses seven integer certificates for $8\le k\le14$.
The threshold $k=8$ is sharp.
\end{abstract}
\begin{keyword}
saturation number \sep extremal graphs \sep periodicity \sep discharging 
\MSC[2020] 05C35 \sep 05C38
\end{keyword}
\end{frontmatter}
\thispagestyle{empty}

\section{Introduction}\label{sec:intro}

All graphs are finite, simple and undirected. For a graph \(G\),
we denote its vertex set, edge set and number of edges by \(V(G)\),
\(E(G)\) and \(e(G)\), respectively. The degree of a vertex \(v\)
is denoted by \(\deg_G(v)\), or simply \(\deg(v)\).
A \emph{leaf} is a vertex of degree one, and a \emph{support} is
a neighbour of a leaf. All paths are simple. The length of a path or cycle is the number
of edges it contains. We write \(\dist_G(v,R)\) for the distance from \(v\) to
\(R\subseteq V(G)\), with \(\dist_G(v,\varnothing)=\infty\).

Given a graph \(F\) with at least one edge, an \(F\)-free graph \(G\)
is \emph{\(F\)-saturated} if adding any missing edge creates a copy
of \(F\). The \emph{saturation number} \(\sat(n,F)\) is the minimum
number of edges in an \(n\)-vertex \(F\)-saturated graph.
A graph attaining this minimum is called \emph{extremal}.
Let \(C_k\) denote the cycle of length \(k\).
A \(C_k\)-free graph is \(C_k\)-saturated if and only if every
nonedge \(xy\) admits an \(x\)--\(y\) path of length \(k-1\),
called a \emph{witness} for \(xy\). Thus every \(C_k\)-saturated
graph is connected and has diameter at most \(k-1\).
A path is \emph{pure} if all its internal vertices have degree two.
Paths with the same ends and pairwise disjoint interiors are
called \emph{parallel}. 

K\'aszonyi and Tuza~\cite{KT} proved that \(\sat(n,F)=O_F(n)\)
for every fixed graph \(F\). Tuza further conjectured that the limit
\(\lim_{n\to\infty}\sat(n,F)/n\) exists for every graph \(F\)
(see~\cite[Conjecture~21]{Survey}). Recently, Calbet and
Freschi~\cite{CF} established a stronger conclusion under the
assumption that \(\liminf_{n\to\infty}\sat(n,F)/n<1\).
They showed that there exists a positive integer \(r\) such that
\(\sat(n,F)-(1-1/r)n\) is eventually constant on each residue
class modulo \(r\).

For triangles, \(\sat(n,C_3)=n-1\), since every \(C_3\)-saturated
graph is connected and the star \(K_{1,n-1}\) is \(C_3\)-saturated.
Ollmann~\cite{Ollmann} and Tuza~\cite{Tuza89}
showed that \(\sat(n,C_4)=\lfloor(3n-5)/2\rfloor\) for \(n\ge5\).
Confirming a conjecture of Fisher, Fraughnaugh and Langley~\cite{FFL},
Chen~\cite{Chen09} proved that
\(\sat(n,C_5)=\lceil10(n-1)/7\rceil\) for \(n\ge21\).
Building on the work of Zhang, Luo and Shigeno~\cite{ZLS},
Lan, Shi, Wang and Zhang~\cite{LSWZ} established that
\(4n/3-2\le\sat(n,C_6)\le(4n+1)/3\) for \(n\ge9\).

For longer cycles, Barefoot et al.~\cite{BCE} proved that
\(\sat(n,C_k)=n+\Theta(n/k)\) for large \(k\) and sufficiently
large \(n\). The upper bound was subsequently improved by
Gould, {\L}uczak and Schmitt~\cite{GLS}.
In 2013, F\"uredi and Kim~\cite[Theorem~2.1]{FK} obtained the
following bounds for \(k\ge7\) and \(n\ge2k-5\).
\[
  \frac{k+3}{k+2}\,n-1
  <\sat(n,C_k)<
  \frac{k-3}{k-4}\,n+\binom{k-4}{2}.
\]
Their construction adds \(k-3\) edges for every \(k-4\) new
vertices. This led them to the following conjecture.

\begin{samepage}
\begin{conjecture}[F\"uredi and Kim~{\cite[Conjecture~2.2]{FK}}]
There exists an integer \(k_0\ge7\) such that, for all
\(k>k_0\),
\(\sat(n,C_k)=\frac{k-3}{k-4}\,n+O(k^2)\),
where the implied constant is independent of \(n\) and \(k\).
\end{conjecture}
\end{samepage}

Recently, Mohammadian, Poursoltani and Tayfeh-Rezaie~\cite[Theorem~1.3]{MPT}
proved that \(\sat(n,C_k)=\frac{k-3}{k-4}n+O_k(1)\) for every
fixed even integer \(k\ge28\). Kim~\cite[Problems~3 and~4]{Kim}
asked whether the same asymptotic formula holds for even integers
\(8\le k\le26\) and odd integers \(k\ge7\).

We prove the conjecture for all $k\ge8$ and establish an eventual
recurrence for $\sat(n,C_k)$. Theorem~\ref{thm:main} settles
Kim's Problem~3 and the cases of Problem~4 with odd $k\ge9$.

\begin{theorem}\label{thm:main}
There is an absolute constant $C$ such that, for all $k\ge8$
and $n\ge1$,
\[
  -C\le \sat(n,C_k)-\frac{k-3}{k-4}\,n<2k^2.
\]
\end{theorem}

\begin{theorem}\label{thm:periodicity}
For each fixed $k\ge8$, there exist integers
$b_0,\ldots,b_{k-5}$ such that, for all sufficiently large $n$,
\[
  \sat(n,C_k)=\frac{(k-3)n+b_i}{k-4}
  \quad\text{if } n\equiv i\pmod{k-4},
  \quad 0\le i\le k-5.
\]
In particular,
\(
  \sat(n+k-4,C_k)=\sat(n,C_k)+k-3.
\)
Consequently, the sequence
\(
  \sat(n,C_k)-\frac{k-3}{k-4}\,n
\)
has least eventual period $k-4$.
\end{theorem}

Section~\ref{sec:common} reduces eventual periodicity to an
order bound for reduced graphs of bounded potential. For $k\ge15$,
Section~\ref{sec:long} gives a self-contained combinatorial proof
of this bound and a uniform lower estimate for the potential.
For $8\le k\le14$, Section~\ref{sec:roots} reduces the problem
to a local allocation inequality, verified by seven integer
certificates in Supplementary Material~S1. Section~\ref{sec:counter}
shows that $k=8$ is sharp.

\section{Preliminaries and reduction to bounded order}\label{sec:common}
Fix $k\ge8$. For a graph $G$, write $n=|V(G)|$ and $e=e(G)$.
Put
\(
  D=k-4,\; q=k-3=D+1,\;
  \alpha_k=\frac{q}{D},\;
  h=\left\lfloor\frac{k-1}{2}\right\rfloor.
\)
Define the potential of $G$ by
\(
  \Phi(G)=De-qn=D(e-n)-n.
\)
We call $G$ \emph{reduced} if it contains no four parallel
pure paths of length $q$.

The next lemma allows us to change the order by $D$ while
preserving both saturation and the potential.

\begin{lemma}\label{lem:delete}
In a $C_k$-saturated graph, one may delete the internal vertices
of any one of four parallel pure paths of length $q$. Given three
such paths, one may add a fourth with new internal vertices.
Both operations preserve $C_k$-saturation and $\Phi$.
\end{lemma}
\begin{proof}
Let $H$ be the larger graph, with parallel paths $P_1,\ldots,P_4$
from $u$ to $v$. For $1\le i\le4$, put
$I_i=V(P_i)\setminus\{u,v\}$ and $H_i=H-I_i$.
Label the paths so that $H_4$ is the smaller graph.
Since the paths are pure and of equal length, interchanging
any two in order from $u$ to $v$ and fixing all other vertices
defines an automorphism of $H$.

Every path or cycle on $k$ vertices in $H$ lies in some $H_i$.
Otherwise it meets all four interiors, at most two of which
contain an endpoint. Since each internal vertex has degree two,
it traverses at least two of the $P_i$ in full and thus has
at least $2q=2k-6>k$ edges, a contradiction.

Suppose first that $H$ is $C_k$-saturated. Then $H_4$ is $C_k$-free.
Since $H_4$ is induced in $H$, any nonedge $xy$ of $H_4$ has a
witness $W$ in $H$. As $W$ has $k$ vertices, it lies in some $H_i$.
If $i\ne4$, interchanging $P_i$ and $P_4$ fixes $x$ and $y$,
which lie outside $I_i\cup I_4$, and maps $W$ into $H_4$.
Thus $H_4$ is $C_k$-saturated.

Conversely, if $H_4$ is $C_k$-saturated, so is each $H_i$.
Any $k$-cycle in $H$ would lie in some $H_i$, a contradiction.
The ends of a nonedge of $H$ meet at most two interiors, so they
lie together in some $H_i$ and have a witness there.
Thus $H$ is $C_k$-saturated.

Finally, deleting $I_4$ removes $q-1=D$ vertices and $q$ edges,
so $\Phi(H)-\Phi(H_4)=Dq-qD=0$.
\end{proof}

\phantomsection\label{sec:upper}
Put $K_0=D\binom D2$. For $n\ge2k-5$, the construction of
F\"uredi and Kim~\cite{FK} gives a $C_k$-saturated graph $G$
of order $n$ with $\Phi(G)<K_0$. To see this, write
\(
 n=k-1+\rho+tD,\; 0\le\rho<D,\; t\ge1 .
\)
Take disjoint sets $A=\{a,a'\}$, $B=\{b,b'\}$ and $W$ with
$|W|=k-5$. Make $A$ and $W$ cliques, leave $B$ independent,
and join each vertex of $B$ to every vertex of $A\cup W$.
There are no edges between $A$ and $W$. Attach a leaf $f_v$
to each of $\rho$ distinct vertices $v$ of $W$. Call this the
base graph. Finally, add $t$ pure $a$--$a'$ paths of length $q$
with pairwise disjoint new interiors.

The base graph has only $k-1$ nonleaves. Its $a$--$a'$ paths
have lengths $1,2,4,\ldots,k-2$. Indeed, $aa'$ and $aba'$ give
the first two lengths, while a path of length three would
require the edge $bb'$. For $4\le d\le k-2$, use $a,b$, then
$d-3$ distinct vertices of $W$, and finally $b',a'$.
Any $C_k$ would traverse an entire new path and return in
$k-q=3$ steps. Since $q>3$, the return path would lie in the
base graph, a contradiction.

Let $xy$ be a nonedge of $G$. If $x,y$ lie on the same new path
$P$, let $j$ be their distance along $P$, allowing either vertex
to be an end. Since $aa'\in E(G)$, we have $2\le j\le q-1$.
Replacing the $x$--$y$ segment by $xy$ gives an $a$--$a'$ path
of length $q-j+1$. Together with a base path of length
$j+2\in\{4,\ldots,k-2\}$, it forms a $C_k$ in $G+xy$.

If $x,y$ are internal to distinct new paths $P,Q$, let their
respective distances from $a$ along these paths be $i\le j$,
by symmetry. Following $P$ from $a$ to $x$, crossing $xy$ and
following $Q$ from $y$ to $a'$ gives a path of length $i+1+q-j$.
The required base length $j-i+2$ lies between $2$ and $q$ and
is available unless $j=i+1$. In that case, interchanging $P$
and $Q$ gives a path of length $j+1+q-i=k-1$, which closes
with $aa'$.

If $x$ is internal to a new path and $y$ lies in the base graph
outside $A$, go $i$ steps from $x$ to the nearer end, say $a$.
A witness for $xy$ needs a further $d=k-1-i$ edges, where
$5\le k-1-\lfloor q/2\rfloor\le d\le k-2$.
The table gives the continuations up to symmetry, with $W_j$
denoting $j$ distinct vertices of $W$ other than those named
separately.
\begin{center}
\begin{tabular}{@{}clc@{}}
\toprule
Target & Sequence starting at $a$ & Free vertices required\\
\midrule
$b$ & $a,a',b',W_{d-3},b$ & $2\le d-3\le k-5$\\
$w$ & $a,a',b,W_{d-4},b',w$ & $1\le d-4\le k-6$\\
$f_w$ & $a,a',b,W_{d-4},w,f_w$ & $1\le d-4\le k-6$\\
\bottomrule
\end{tabular}
\end{center}

It remains to consider nonedges of the base graph. Up to symmetry,
the only ones between nonleaves are $aw$ with $w\in W$ and $bb'$.
For $aw$, follow a new path to $a'$ and then use $b,w$.
For $bb'$, use $ba$, a new path and $a'b'$. Both witnesses have
length $q+2=k-1$. From a leaf $f_v$, start with $f_v,v$ and
traverse the remaining vertices of $W$, reserving $w\ne v$ if
the target is $w$ or $f_w$. For targets $a,b,w,f_w$,
respectively, append
\[
 b,a',b',a\qquad b',a,a',b\qquad b,a,a',b',w\qquad b,a,b',w,f_w .
\]
These four paths have length $k-1$, since the first two have
$(k-5)+4$ edges and the last two have $(k-6)+5$.

Thus $G$ is $C_k$-saturated with $e=\binom q2+4+\rho+tq$, so
\[
 \Phi=D\binom D2-3-\rho<K_0.
\]

This bound and Lemma~\ref{lem:delete} yield the following reduction.

\begin{lemma}\label{lem:reduce}
Fix $k\ge8$. Suppose that, for some integer $M_k\ge2k$, every
reduced $C_k$-saturated graph with $\Phi<K_0$ has order at most
$M_k$. Then Theorem~\ref{thm:periodicity} holds for this $k$,
with the formula and recurrence valid for all $n>M_k$.
Moreover, $\sat(n,C_k)-\alpha_k n\ge-\alpha_k M_k$ for all $n$.
\end{lemma}
\begin{proof}
Let $G$ be extremal of order $n>M_k$. The
\hyperref[sec:upper]{construction above} gives $\Phi(G)<K_0$,
so $G$ is not reduced. Apply Lemma~\ref{lem:delete} repeatedly.
Each deletion lowers the order by $D$ and preserves saturation
and $\Phi$. The resulting reduced graph has order at most $M_k$
and retains three parallel pure paths of length $q$ from the
last deletion.

For $0\le i<D$, let $\mathcal G_i$ consist of all reduced
$C_k$-saturated graphs $F$ with $|V(F)|\le M_k$ and
$|V(F)|\equiv i\pmod D$ that contain three parallel pure paths
of length $q$.
Starting above $M_k$ in each residue class shows that
$\mathcal G_i$ is nonempty. Since it is finite up to isomorphism,
the integer
\(
 c_i=\min_{F\in\mathcal G_i}\Phi(F)
\)
exists. For $n>M_k$ with $n\equiv i\pmod D$, deletion gives
$D\sat(n,C_k)-qn\ge c_i$. Conversely, take a minimiser
$F\in\mathcal G_i$ and apply the addition in Lemma~\ref{lem:delete}
exactly $(n-|V(F)|)/D$ times. The resulting saturated graph has
order $n$ and potential $c_i$. Thus equality holds, giving the
formula with $b_i=c_i$ and hence the recurrence.

The error $\sat(n,C_k)-qn/D$ therefore has period $D$ for $n>M_k$.
For any positive eventual period $p$, the difference
$\sat(n+p,C_k)-\sat(n,C_k)=qp/D$ is integral for all sufficiently
large $n$. Since $q=D+1$, we have $D\mid p$.
Finally, $c_i\ge-qM_k$ since $e(F)\ge0$. Dividing by $D$ gives
the lower bound for $n>M_k$, and for $n\le M_k$ it follows
from nonnegativity.
\end{proof}

For $n\ge2k-5$, the \hyperref[sec:upper]{same construction} gives
$\sat(n,C_k)-\alpha_k n<\binom D2$. For smaller $n$,
$\sat(n,C_k)\le\binom n2<2k^2$. This proves the upper bound in
Theorem~\ref{thm:main}.

For the order bound in Lemma~\ref{lem:reduce} and the uniform
lower estimate, we need two structural lemmas. Let \(G\) be a
\(C_k\)-saturated graph of order \(n\ge k\). The first lemma
is due to Barefoot et al.~\cite{BCE}. We follow the proof of
Mohammadian et al.~\cite[Lemma~4.1]{MPT}.

\begin{lemma}\label{lem:leaf}
Every support in \(G\) is adjacent to exactly one leaf and has
degree at least three. Moreover, every nonleaf neighbour of a
support has degree at least three, and any two adjacent supports
both have degree at least four.
\end{lemma}

\begin{proof}
Let \(f\) be a leaf at \(s\). By connectivity \(s\) has another
neighbour \(v\). A witness for \(fv\) starts with \(fs\) and
cannot go directly to \(v\), so \(s\) has a third neighbour and
\(v\) is not a leaf. This holds for every \(v\ne f\) adjacent to \(s\).

For any path \(suz\) with \(z\ne f\), deleting \(f\) from a
witness for \(fz\) gives an \(s\)--\(z\) path of length \(k-2\)
through \(u\). Indeed, a path missing \(u\) would close a \(C_k\)
with \(suz\). If \(u\) has degree two or is a support of degree
three, take \(z\) to be its other nonleaf neighbour. The path would
have to be \(suz\), since no internal vertex is a leaf. This is
impossible, and applying the assertion in both directions to
adjacent supports proves the lemma.
\end{proof}

\begin{lemma}\label{lem:roots}
For every integer $T\ge4$ there is a nonempty set $R$ of nonleaves containing every vertex of degree at least $T$ and at most
\(
 B(T)=3(T+1)^k2^{2T^h}
\)
further vertices, such that $d(v)=\dist_G(v,R)\le h$ for every $v$. If $k$ is odd, the ends of every edge at depth $h$ have shortest paths to $R$ through a common vertex at depth one.
\end{lemma}
\begin{proof}
Select every vertex of degree at least $T$ as a root.
If some vertex is farther than $h$ from these roots, choose
one such vertex $z$ and add all nonleaves in the ball of
radius $r_0=k-1-h$ about $z$. Since $r_0\le h+1$, all vertices strictly inside the ball have degree below $T$. Thus at most $(T+1)^k$ roots are added, regardless of the degrees on its boundary. For a vertex outside the ball, a shortest path to $z$ meets the boundary at an internal vertex at distance at most $k-1-r_0=h$ from its starting point. Every leaf in the ball has its neighbour there, even if $z$ itself is a leaf. Thus every vertex has
distance at most $h$ from the current root set. We call a vertex's
distance from this set its \emph{depth}.

This suffices for even $k$. Suppose $k=2h+1$. Call an edge bad
if both ends have depth $h$ and their sets of nearest roots are
disjoint. Neither end is a leaf, since each also has a neighbour at depth $h-1$. Each end has at most $T^h$ nearest roots, as only vertices of degree below $T$ occur before the last vertex of a shortest path to a root.

In the graph with the current roots removed, take a maximal family of bad edges such that endpoints of different edges are at distance greater than $2h$. For any two endpoints on different chosen edges there is a path in $G$ of length at most $2h$. It meets a root. Its two portions up to the first and last roots have length at least $h$ each. Thus these roots coincide and are nearest to both endpoints.

Independently colour the roots red or blue with equal probability. For each chosen edge prescribe red for all nearest roots of one end and blue for all nearest roots of the other. Disjointness for that edge gives probability at least $2^{-2T^h}$. The events for different edges are mutually exclusive, by comparing a red end of one with a blue end of the other. This is a two-colour version of the set-pairs argument of Bollob\'as~\cite{Bollobas}. At most $2^{2T^h}$ edges were chosen.

By maximality both ends of every bad edge lie within $2h+1=k$ steps of a chosen endpoint in the graph without roots. Add all bad-edge endpoints to the roots. Including the preceding ball, the number of additional roots is at most
\(
 (1+2\cdot2^{2T^h})(T+1)^k\le B(T).
\)
Depths can only decrease. If both ends of an edge still have
depth $h$, they had depth $h$ before and the edge was not bad.
Their former common nearest root is still nearest to both.
Two shortest paths to this root meeting only there would form
a $C_k$ with the edge. Hence they meet at positive depth.
Using a common suffix from such a meeting point gives shortest
paths through the same vertex at depth one.

\end{proof}

\section{A direct proof for \texorpdfstring{$k\ge15$}{lengths at least 15}}\label{sec:long}

Fix $k\ge15$ and let $G$ be a $C_k$-saturated graph of order
$n\ge k$. We first obtain a linear lower bound on $\Phi(G)$
for reduced graphs and then prove $\Phi(G)\ge-M_0k$ without
the reduction hypothesis, with $M_0$ absolute.

Give each support weight two and every other nonleaf weight one.
Write
\(w(Y)=\sum_{t\in Y}w(t)\). By Lemma~\ref{lem:leaf}, the total
weight is \(n\).

For a pure path \(P=v_0\cdots v_L\), an \emph{external} path
joins its ends and avoids its interior. Such a path cannot have
length \(k-L\), since it would form a \(C_k\) with \(P\). For \(2\le j<\min\{L,k-1\}\), a witness for
\(v_0v_j\) forces an external path of length \(k-1-L+j\).
Indeed, the direct segment is too short, so the witness must reach
\(v_j\) along the last \(L-j\) edges of \(P\) in reverse.

Every cycle of length \(L\ge4\) has at least two vertices of
degree at least three. Otherwise label the cycle in order from
\(v_0\), the only possible exception to degree two. Any path
from \(v_0\) to another cycle vertex must stay on the cycle.
A witness for \(v_0v_2\) forces \(L-2=k-1\), so \(L=k+1\).
A witness for \(v_0v_3\) would then require \(L-3=k-1\),
a contradiction.

\begin{lemma}\label{lem:arms}
Let \(P\) and \(Q\) be pure paths of lengths \(L\ge4\) and
\(L'\ge4\), respectively, with common end \(u\) and other ends
\(y\) and \(z\). Suppose that \(P\) and \(Q\) have no common
vertices other than \(u\) and possibly \(y=z\).
Then at least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There exists a \(u\)--\(y\) path of length \(k-L-2\)
avoiding the internal vertices of both \(P\) and \(Q\).
\item \(y\ne z\), and there exists a \(y\)--\(z\) path of length
\(k+2-L-L'\) avoiding the internal vertices of both \(P\) and \(Q\).
\end{enumerate}
\end{lemma}

\begin{proof}
For \(i=1,2\), take a witness between the vertices at distances
\(i\) on \(P\) and \(i+1\) on \(Q\), measured from \(u\).
The two initial segments from these vertices are forced up to ends
of \(P,Q\). The intervening path misses both interiors, since
re-entering either would force a repeated vertex. Subtracting the
two segment lengths from \(k-1\) gives
\[
\begin{array}{c|cccc}
\text{ends reached}&(u,u)&(u,z)&(y,u)&(y,z)\\ \hline
\text{remaining length}&k-2i-2& k-L'& k-L-2& k+2i-L-L'.
\end{array}
\]
The first entry is positive although the ends coincide, and the
second would close a \(C_k\) with \(Q\). The third gives (i).
If only the fourth occurs, then \(y=z\) would force both remaining
lengths to be zero, though they differ by two. Hence \(y\ne z\)
and \(i=1\) gives (ii).
\end{proof}

For Proposition~\ref{prop:large}, assume that \(n>2k\) and
\(G\) is reduced. Write \(k=2h+1+\varepsilon\), where
\(\varepsilon\in\{0,1\}\). Thus \(h\ge7\) and
\(D=2h-3+\varepsilon\). For an integer \(T\ge4\) to be fixed
later, choose \(R\) by Lemma~\ref{lem:roots}.

The \emph{depth} of \(v\) is \(d(v)=\dist_G(v,R)\).
Adjacent depths differ
by at most one. An edge within one level is a \emph{level edge}.
Choose for each nonroot a \emph{parent} one level nearer \(R\).
Colour the parent edges black and all remaining edges grey. The black
edges form a rooted spanning forest, so with \(g\) grey edges we have
\(e(G)=n-|R|+g\). Every leaf edge is black. The choices of shortest
paths in Lemma~\ref{lem:roots} can depend on the edge and need not
follow this forest.

Partition the edges into segments by extending in both directions
through nonroot vertices of degree two. This terminates since \(G\)
is connected and \(R\ne\varnothing\). A closed segment must be a
triangle by the cycle observation above. Let \(\La\) consist of the
segments of length at least \(h+1+\varepsilon\), called \emph{long
paths}. They have distinct ends, pairwise disjoint interiors and
no leaf ends by Lemma~\ref{lem:leaf}. Delete their interiors and
all leaves to obtain \(H\). Every shortest path from \(H\) to \(R\)
stays in \(H\), since traversing a whole long path takes more than
\(h\) edges.

On \(P\in\La\) of length \(L\) with ends \(u,v\), the \(L-1\)
internal vertices must choose parents on \(P\), and neither end
can do so by the shortest-path observation. Thus \(P\) has a unique
grey edge \(xy\), in the order \(u,x,y,v\). The two black portions
run down from the ends, so
\(
 L+d(u)+d(v)=1+d(x)+d(y)\le 2h+1=k-\varepsilon.
\)
Put \(s_P=k-3-L\). The grey edges of \(H\) are called \emph{ordinary},
and form a set \(\mathcal N\) of size \(m=g-|\La|\).
A \emph{multiple end} belongs to at least two long paths.
A \emph{detour} for \(P\) is a \(u\)--\(v\) path in \(H\).
The following lemma extends the detour argument of
Mohammadian et al.~\cite[Lemma~4.3]{MPT} to odd \(k\).

\begin{lemma}\label{lem:detour}
Let \(P=ux_1x_2\cdots x_{L-1}v\in\La\) be a path of length \(L\).
Then the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(P\) has a detour of length \(s_P+4\) unless there exists
another long path with the same ends as \(P\) and both paths
have length \(h+1\).

\item Let \(Q=uy_1y_2\cdots y_{L'-1}w\in\La\) be a path of
length \(L'\) distinct from \(P\). Then \(P\) has a detour
of length \(s_P+1\) unless \(L=L'=h+1\), \(v\ne w\) and
\(vw\in E(H)\). In this exceptional case, there exists a path
of length \(h-1\) in \(H\) from \(u\) to one of \(v\) and \(w\)
passing through the other.

\item If \(v=w\) and \(L=L'=h+1\) in \textup{(ii)}, then
\(P\) has detours of lengths \(s_P+1\) and \(s_P+2\).
\end{enumerate}
In particular, if \(P\) has a multiple end, then \(s_P\ge0\)
and \(P\) has at least two detours of distinct lengths.
\end{lemma}

\begin{proof}
A path between vertices of \(H\) that leaves \(H\) must traverse
a whole long path. The external path forced by separation two on
\(P\) has length \(k+1-L=s_P+4\le h+1\). It can leave \(H\)
only by being another long path of length \(h+1\), forcing
\(L=h+1\) as well. This proves (i).

Lemma~\ref{lem:arms} gives the detour of length \(s_P+1\le h-2\)
in (ii) unless \(v\ne w\) and
\(1\le k+2-L-L'\le1-\varepsilon\). Then \(k=2h+1\),
\(L=L'=h+1\) and \(vw\in E(H)\). A witness for \(x_1y_1\)
cannot go towards \(u\) on both paths (length two), or towards
\(v,w\) on both (length at least \(2h+1\)). Its middle part thus
joins \(u\) to, say, \(v\) in \(2h-h-1=h-1\) edges in \(H\).
It must pass through \(w\), since otherwise appending \(vw\)
would close a \(C_k\) with \(Q\).

In (iii), the first detour follows from (ii). A witness for
\(x_2y_2\) cannot go to the same end on both paths, which would
give length four or \(2h-2\). The middle part has length
\(2h-2-(h-1)=h-1=s_P+2\) and lies in \(H\).
Finally, (ii) gives \(s_P\ge0\) by positivity of the detour length,
or \(s_P=h-3\) in the exceptional case. In that case the path
through the other end gives a detour of length at most \(s_P+2\)
for each path. Together with (i) or (iii) this gives two lengths.
\end{proof}

To estimate detour lengths, let \(K\) consist of \(R\) and the
vertices on the black paths from the ends of ordinary edges
to their roots. Call \(H[K]\) the \emph{core} and put
\(U=V(H)\setminus K\). Since \(K\) is closed under taking parents
and contains both ends of every ordinary edge, each component of \(H[U]\) is a
black tree attached by one edge to \(K\). Thus all paths in \(H\)
between core vertices stay in the core. For \(t\in V(H)\), let
\(\pi(t)\) be its first ancestor in \(K\), allowing \(t\) itself,
and write \(r(t)=d(t)-d(\pi(t))\). If \(P\) has a multiple end,
then \(\pi(u)\ne\pi(v)\), since otherwise the \(u\)--\(v\) path
in \(H\) would be unique, contrary to Lemma~\ref{lem:detour}.
Every detour then has length at least \(r(u)+r(v)+1\).

A \emph{terminal} is a vertex in \(U\) with no child in \(H\). Let \(p\)
be their number. Each terminal has just one neighbour in \(H\).
Without an incident long path it would be a leaf or a support of
degree two. With such a path it cannot be a support, and as a
nonroot end of a segment it has degree at least three.
Thus each terminal can choose two distinct incident long paths.

For \(P\) with ends \(u,v\), put \(z=\pi(u)\) if \(u\) chose \(P\)
and \(z=u\) otherwise. Define \(z'\) from \(v\) in the same way.
Write \(i=d(z),\,j=d(z')\) and \(c_P=d(u)+d(v)-i-j\).
If \(c_P>0\), then \(P\) has a multiple end. Hence the tree
portions at the two ends are disjoint and forced on every detour
because their projections are distinct. Removing the selected portions
leaves a \(z\)--\(z'\) path shorter by \(c_P\), with \(z\ne z'\).
This also holds trivially for \(c_P=0\). See Figure~\ref{fig:projection}.
Since every vertex in \(U\) has a terminal descendant and each
terminal has weight one,
\[
 \sum_{P\in\La}c_P=2\sum_{t\text{ terminal}}r(t)
 \ge 2|U|\ge w(U)+p .
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
    x=1cm,y=1cm,
    line width=.75pt,
    font=\small,
    dot/.style={circle,fill=black,minimum size=4pt,
                inner sep=0pt},
    every label/.style={inner sep=2pt}]

\draw[black!45,fill=black!4,rounded corners=4pt]
    (-2.8,-.85) rectangle (2.8,.7);
\node at (0,-.52) {Core \(H[K]\)};

\draw (-5.7,0)--(-1.8,0)
      (1.8,0)--(5.7,0);

\draw (-1.8,0)--(-.45,0)
      (.45,0)--(1.8,0);
\node at (0,.02) {\(\cdots\)};

\draw (-5.7,0)--(-3.6,1.65)--(-.8,1.65);
\draw (5.7,0)--(3.6,1.65)--(.8,1.65);

\draw[line width=1.7pt,black!50]
    (-.8,1.65)--(.8,1.65);

\node[dot,label=left:\(u\)] at (-5.7,0) {};
\node[dot,label=right:\(v\)] at (5.7,0) {};
\node[dot,label=above:{\(z=\pi(u)\)}] at (-1.8,0) {};
\node[dot,label=above:{\(z'=\pi(v)\)}] at (1.8,0) {};
\node[dot,label=above:\(x\)] at (-.8,1.65) {};
\node[dot,label=above:\(y\)] at (.8,1.65) {};

\node[fill=white,inner sep=1pt] at (-2.5,1.65)
    {\(\cdots\)};
\node[fill=white,inner sep=1pt] at (2.5,1.65)
    {\(\cdots\)};

\node[below=3pt] at (-3.75,0) {\(r(u)\)};
\node[below=3pt] at (3.75,0) {\(r(v)\)};
\node at (-4.85,1.28) {\(P\)};

\end{tikzpicture}
\caption{A long path \(P\) and a detour for \(P\).
The edge \(xy\) is the unique grey edge of \(P\).
When both terminals \(u\) and \(v\) choose \(P\), deleting
the two outer black subpaths of the detour leaves a path
in the core and reduces its length by \(c_P=r(u)+r(v)\).}
\label{fig:projection}
\end{figure}

\begin{lemma}\label{lem:simultaneous}
For every \(P\in\La\) with a multiple end, we have \(s_P\ge c_P\).
\end{lemma}

\begin{proof}
If \(P\) has a detour of length at most \(s_P+1\), the remaining
path has positive length, as required. Otherwise take another long
path \(Q\) at a multiple end \(u\), with other end \(w\).
Lemma~\ref{lem:detour}(ii) forces \(L=L'=h+1\), \(vw\in E(H)\)
and a path of length \(h-1\) from \(u\) to \(v\) through \(w\).
The other order would already reach \(v\) in at most \(h-2=s_P+1\)
edges. By (iii) there is no parallel copy of \(P\) of length \(h+1\),
so (i) gives a detour of length \(h+1\). It cannot end in \(wv\),
since removing that edge would close a \(C_k\) with \(Q\).
Thus \(v\) is not a terminal. The initial part to \(w\) on the
first path has length at least \(r(u)+1\) by the distinct projections
for \(Q\). Hence \(c_P\le r(u)\le h-3=s_P\).
\end{proof}

Allow \(\beta_P=3\) if some end of \(P\) is a root incident with
exactly one long path, and zero otherwise. Then
\(\sum_P\beta_P\le3|R|\). Put
\[
 \eta_P=k-L-d(u)-d(v)\ge\varepsilon,\qquad
 \xi_P=s_P+\beta_P-c_P=i+j-3+\beta_P+\eta_P .
\]
To allocate \(\xi_P\) to the two ends, define the \emph{exits}
of \(t\in K\setminus R\) to be its child edges in the core and
its incident ordinary edges. Their number
\(\nu(t)=\deg_{H[K]}(t)-1\) is positive by the definition of \(K\).
Write \(x_+=\max\{x,0\}\). For \(t\in V(H)\), put \(A(t)=(d(t)-1)_+\)
if \(k\) is even and \(A(t)=(d(t)-2)_++E(t)\) if \(k\) is odd.
Here \(E(t)=0\)
except in the following two cases, taken in order. On the black
path \(t_0\cdots t_a=t\) from a root we require \(t\in K\),
\(a\ge2\), \(\nu(t_2)=\cdots=\nu(t_a)=1\), and the exit of \(t\)
to lead to a child \(b\) in the core.
\begin{enumerate}[label=\textup{(\Roman*)}]
\item If \(\nu(t_1)=1\), put \(E(t)=1\).
\item If \(\nu(b)=1\) and its exit leads to depth \(a+2\),
put \(E(t)=1/2\). This second step may use a grey edge.
\end{enumerate}

\begin{lemma}\label{lem:allocation}
For every \(P\in\La\), we have \(\xi_P\ge A(z)+A(z')\).
\end{lemma}

\begin{proof}
If \(\beta_P=3\) the claim follows from \(A(t)\le d(t)\).
Assume \(\beta_P=0\). For \(i,j>0\) and \(\eta_P\ge1\),
the sum is at most \(i+j-2\le\xi_P\). If one depth is zero,
\(P\) has a multiple end, since this zero comes from a terminal
or from a root with no allowance. Put \(a=\max\{i,j\}\).
Lemma~\ref{lem:simultaneous} suffices for \(a\le1\). A detour of
length at most \(s_P+1\) gives \(a\le\xi_P+1\) by projection,
which also suffices. This settles even \(k\) by Lemma~\ref{lem:detour}.

For odd \(k\) we need two observations. If \(E(t)>0\), every
shortest path from \(t\) to \(R\) passes through \(w_t=t_1\),
since in the core the intermediate vertices have only their two chain
edges. Any other \(t\)--\(w_t\) path in \(H\) must first go down
and has length at least \(a+3\). Under (I) it must arrive via
\(t_0\), costing at least \(1+(a+1)+1\) edges.
Under (II) its first two steps reach depth \(a+2\), so it needs
at least \(a+1\) more. Also, if two such vertices have the same
\(w_t\) and one satisfies (I), they lie on one chain, since
\(w_t\) also has just one exit. Between depths \(i,j\) on that
chain a path in \(H\) has length \(|i-j|\) or at least \(i+j+2\).
Indeed, a different path must go down from the deeper vertex
and return through the root to the shallower one.

Suppose \(i,j>0\) and \(\eta_P=0\). The grey edge of \(P\) has
both ends at depth \(h\). The shortest paths in Lemma~\ref{lem:roots}
cannot use this level edge, so they follow \(P\) out to \(u,v\),
pass through \(z,z'\) and have a common vertex of depth one.
By Lemma~\ref{lem:detour}(i),(iii) there is a \(z\)--\(z'\) path
of length \(\xi_P+4=i+j+1\) or \(\xi_P+2=i+j-1\).
If \(i=j=1\) the common vertex would give \(z=z'\).
If \(i\ge2,j=1\), failure of the claim requires \(E(z)>0\).
Then \(z'=w_z\), but neither \(i+2\) nor \(i\) is possible by
the first chain bound. Interchanging ends covers \(i=1\).
If \(i,j\ge2\), failure requires \(E(z)+E(z')>1\). Both are
positive, one is one, and \(w_z=w_{z'}\). Both candidate lengths
lie strictly between \(|i-j|\) and \(i+j+2\), a contradiction.

It remains to consider a zero depth with \(a\ge2\) and no detour
of length at most \(s_P+1\). As in the proof of
Lemma~\ref{lem:simultaneous}, choose a multiple end \(u\) of
\(P\) and another long path \(Q\) from \(u\) to \(w\).
Since \(v\) is not a terminal, \(z'=v\). Shortening the
\(u\)--\(v\) path through \(w\) gives a path of length
\(\xi_P+2\ge a\) from \(z\) to \(v\). It retains \(w\), since
\(\pi(w)\ne\pi(u)\). Failure is possible only at equality, by
integrality, with positive \(E\) at depth \(a\). This path is then
shortest, \(w,v\) are consecutive since they are adjacent, and
\(z,v,w\) all belong to the core.

We already have a detour of length \(h+1\) for \(P\).
For \(Q\), a parallel copy of length \(h+1\) would give a
detour of length \(h-1\) by Lemma~\ref{lem:detour}(iii).
If it misses \(v\), appending \(wv\) closes a \(C_k\) with \(P\).
If it meets \(v\), it reaches \(v\) in at most \(h-2\) steps.
Both are impossible, so (i) gives a detour of length \(h+1\)
for \(Q\) as well. Neither long detour ends with \(vw\) in
either direction, as deleting it would close a
\(C_k\) with the other long path. Removing the common initial
tree portion from \(u\) to \(z\) leaves paths from \(z\) to \(v,w\)
of length \(h+1-c_P=a+2\) in the core.

If \(v\) is the root, then \(w=w_z\), contradicting the first
chain bound for the path to \(w\). If \(z\) is the root, \(w\)
is the parent of \(v\). Under (I) the path from \(w\) to \(z\)
avoiding \(wv\) is forced up the chain to \(z\) in \(a-1\) steps.
Under (II) the path from \(v\) to \(z\) avoiding \(vw\) must first
descend twice, costing at least \(2+(a+2)\) steps. Neither length
is \(a+2\).
\end{proof}

Put \(\Xi=\sum_{P\in\La}\xi_P\) and define the surplus
\(
 \Psi=Dm+p+\Xi-w(K\setminus R).
\)
If \(I\) is the union of the long-path interiors, then
\(n=|I|+w(U)+w(K\setminus R)+w(R)\). As \(D=(L-1)+s_P\),
\[
 \begin{aligned}
 Dg&=|I|+Dm+\sum_P(c_P+\xi_P-\beta_P)\\
   &\ge |I|+w(U)+Dm+p+\Xi-3|R|\ge n+\Psi-5|R|.
 \end{aligned}
\]
Thus \(\Phi(G)\ge\Psi-(D+5)|R|\). To prove \(m=O_k(\Psi)\)
independently of \(T\), we use \(p+\Xi\) to cover part of the
weight of \(K\setminus R\) and distribute the remainder among
the ordinary edges.

Assign each nonroot core vertex the first applicable type in
Table~\ref{tab:types}.
The branching types are \(\W J,\W S\).
All other types have one exit. Type \(\W L\) cannot support a leaf,
since a long path starts with a neighbour of degree two.
Types \(\W N,\W A\) have degree two and three in \(G\), respectively.
By Lemma~\ref{lem:leaf} neither can be adjacent to any support.
Read types from the root downwards, omitting the root, to form a word.

\begin{table}[htbp]
\centering
\caption{The types, weights and reserved amounts of vertices
in \(K\setminus R\).}
\label{tab:types}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}clcc@{}}
\toprule
Type & Condition & \(w(t)\) & \(B_t\)\\
\midrule
\(\W J\) & \(\nu(t)\ge2\) and \(t\) is not a support
    & \(1\) & \(0\)\\
\(\W S\) & \(\nu(t)\ge2\) and \(t\) is a support
    & \(2\) & \(0\)\\
\(\W U_0\) & \(t\) has a child in \(U\) and is not a support
    & \(1\) & \(1+2A(t)\)\\
\(\W U_1\) & \(t\) has a child in \(U\) and is a support
    & \(2\) & \(1+2A(t)\)\\
\(\W L\) & \(t\) is an end of a long path
    & \(1\) & \(A(t)\)\\
\(\W N\) & \(t\) is not a support
    & \(1\) & \(0\)\\
\(\W A\) & \(t\) is a support
    & \(2\) & \(0\)\\
\bottomrule
\end{tabular}
\end{table}

The reserved amounts \(B_t\) satisfy \(\sum B_t\le p+\Xi\).
At either \(\W U\) type choose a terminal in an attached tree.
Use its unit from \(p\) and the two allocations \(A(t)\) from
the paths it chose. At \(\W L\) choose one incident long path
and use its allocation there. Distinct vertices of either \(\W U\) type use distinct terminals,
since the projection is unique. Their allocations come from
ends in \(U\), disjoint from the ends used at \(\W L\). Lemma~\ref{lem:allocation} bounds
the total taken from each path. Write \(p_0\) for the number of
unused terminal units and \(\omega_P\) for \(\xi_P\) less the
allocations actually used from \(P\). Thus
\(
 p+\Xi-\sum_t B_t=p_0+\sum_P\omega_P,\qquad
 \omega_P\in\tfrac12\mathbb Z_{\ge0}.
\)
An unused end leaves at least its own allocation in this remainder.

Set \(F=0\) on roots and \(\nu^*(t)=\min\{\nu(t),4\}\) off the roots.
At a nonroot core vertex \(t\) with parent \(v\), we add its
weight to the incoming charge, deduct up to \(B_t\) and divide
by the capped number of exits. Thus the charge per exit is
\[
 F(t)=\frac{(F(v)+w(t)-B_t)_+}{\nu^*(t)}.
\]
Summing \(\nu(t)F(t)\ge F(v)+w(t)-B_t\) cancels all transfers
along black core edges. Only the two incidences of each ordinary
edge remain on the left. With \(\rho(xy)=D-F(x)-F(y)\) this gives
\[
 \Psi\ge p_0+\sum_P\omega_P+\sum_{xy\in\mathcal N}\rho(xy).
\]
Capping the denominators makes the positive balances uniformly
separated from zero at bounded depth.

For \(xy\in\mathcal N\), go up from \(x\) to the first root or
vertex outside types \(\W N,\W A\). Call it the \emph{stop} \(u\)
and the vertices below it through \(x\) the \emph{tail}.
Put \(a=d(u)\), \(\tau=d(x)-a\). Use \(v,b,\tau'\) at \(y\).
Each tail consists of \(\W N\)'s or a single \(\W A\).
In the latter case \(d(x)<h\) because of the leaf, and the other
tail is empty. Let \(\delta,\delta'\) indicate these single
\(\W A\) tails. Then
\(
F(x)+F(y)=F(u)+F(v)+\ell+\delta+\delta',
 \qquad \ell=\tau+\tau'\le h-1+\varepsilon .
\)
Indeed, tail vertices have a unique exit and no reservation, so the
two tails are disjoint (their exits lead to different incidences).
If \(\ell\ge h+\varepsilon\), the tails consist of degree-two
vertices and give a segment of length \(\ell+1\) with \(xy\),
since the stops are roots or have degree at least three.
This would be a long path or a closed segment of length at least
four, both impossible.

Call \(xy\) a \emph{top edge} if \(k\) is odd and \(d(x)=d(y)=h\).
Each of its two words through the stop must contain a branch.
Otherwise the entire chain from depth one to that endpoint would
have only two connections to the rest of the core, the root edge
and \(xy\). A shortest path from that endpoint must go up the
chain, while one from the opposite endpoint can enter it through
neither edge, contrary to Lemma~\ref{lem:roots}.

We bound the charge at a stop in terms of its depth and tail length.

\begin{lemma}\label{lem:table}
Let \(xy\in\mathcal N\), and let \(u\) be the stop corresponding
to \(x\), with \(a=d(u)\) and \(\tau=d(x)-a\).
Then \(F(u)\le M(a,\tau)\), where \(M(a,\tau)\) is given in
Table~\ref{tab:max}, with the last row taking precedence whenever
applicable. For even \(k\) the bounds at depths one through four
can always be replaced by \(1,2,2,5/2\), respectively.
For a nonsupport stop at depths two through four, Table~\ref{tab:high}
lists all words that can exceed the indicated cutoffs. For odd
\(k\) this latter assertion assumes that the stop has a child
in the core whose unique exit leads one level deeper.

Moreover, if \(a=4\) and \(\tau\ge2\), then \(F(u)\le9/4\)
unless the word corresponding to the black path from the root
to \(u\) is either \(\W{AJAL}\) or \(\W{ALAJ}\), and the vertex
of type \(\W J\) has exactly two exits.
\end{lemma}

\begin{table}[htbp]
\centering
\caption{Upper bounds \(M(a,\tau)\) on the charge at a stop
of depth \(a\) with a tail of length \(\tau\).}
\label{tab:max}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcccccc@{}}
\toprule
 & \(a=0\) & \(a=1\) & \(a=2\) & \(a=3\) & \(a=4\) & \(a\ge5\)\\
\midrule
\(\tau=0\)
  & \(0\) & \(1\) & \(3\) & \(3\) & \(3\) & \(a/2\)\\
\(\tau=1\)
  & \(0\) & \(1\) & \(2\) & \(5/2\) & \(5/2\) & \(a/2\)\\
\(\tau\ge2\)
  & \(0\) & \(1\) & \(2\) & \(2\) & \(5/2\) & \(a/2\)\\
Top edge, \(\tau\ge2\)
  & --- & \(1/2\) & \(3/2\) & \(2\) & \(5/2\) & \(a/2\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering\small
\caption{Words whose upper bounds exceed the stated cutoffs.
Each branch is assigned two exits. For odd \(k\) we assume two
downward steps.}
\label{tab:high}
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcll@{}}
\toprule
Depth and cutoff & Bound & Even \(k\) & Odd \(k\)\\
\midrule
\(2,\ >1\)&2&\(\W{AL}\)&\(\W{AL}\)\\
 &\(3/2\)&\(\W{AJ}\)&\(\W{AJ},\W{SL}\)\\
\(3,\ >3/2\)&2&\(\W{LAJ},\W{LAL}\)&\(\W{JAL},\W{LAJ},\W{LAL}\)\\
 &\(7/4\)&\(\W{JAJ}\)&\(\W{JAJ}\)\\
\(4,\ >2\)&\(5/2\)&\(\W{ALAJ}\)&\(\W{AJAL},\W{ALAJ}\)\\
 &\(9/4\)&\(\W{AJAJ}\)&\(\W{AJAJ},\W{SLAJ}\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
For a vertex \(t\) of depth \(i\), write \(p\) for the charge
sent by its parent, \(Q=\nu^*(t)\) and \(A=A(t)\). The recurrence
for \(F\) gives
\[
\begin{array}{c|cccc}
\text{type}&\W N&\W A&\W J&\W S\\ \hline
F(t)&p+1&p+2&(p+1)/Q&(p+2)/Q
\end{array}
\]
\[
\begin{array}{c|ccc}
\text{type}&\W L&\W U_0&\W U_1\\ \hline
F(t)&(p+1-A)_+&(p-2A)_+&(p+1-2A)_+
\end{array}
\]
The parent of an \(\W N\) is a nonsupport, and the parent of an
\(\W A\) is a nonsupport stop, unless it is a root. A support
cannot follow \(\W N\) or \(\W A\). These restrictions also
apply when the child is the last letter of a prefix.

Say that \(t\) has two downward steps if it has a child in the
core whose only exit leads one level deeper. This second edge may
be grey. With a child and \(i\ge2\), the odd rule adds one to
\(i-2\) on a branchless prefix ending at a one-exit vertex.
With two downward steps it adds \(1/2\) if the only branch is at
level one. In particular, if a one-exit vertex has a child, its
parent has two downward steps. The even rule \(A=i-1\) always
deducts at least as much. For an upper bound we may replace any
branch denominator by two. This preserves the positions of the
branches and all deductions, and each displayed expression is
nondecreasing in \(p\).

Suppose first that the vertex has a child.
At level one the charges in the order
\(\W N,\W A,\W J,\W S,\W L,\W U_0,\W U_1\) are
\(1,2,1/Q,2/Q,1,0,1\). At level two, \(\W N\) receives at most
one, while \(\W A\) can follow only \(\W J,\W L,\W U_0\).
Thus the only words exceeding two are \(\W{LA}\) and \(\W{JA}\),
with charges \(3\) and \(2+1/Q\), respectively. Indeed, both
branches send at most \(3/2\), since \(\W S\) cannot follow
\(\W A\). A one-exit stop after a nonbranch has \(A=1\), and
after a branch its input is at most one, so it sends at most two.

For Table~\ref{tab:high}, consider a nonsupport stop, assuming
two downward steps when \(k\) is odd. A final
\(\W U_0\) sends at most one. A final \(\W J\) can exceed one only
after \(\W A\), giving \(3/Q\). A final \(\W L\) after a
nonbranch can exceed one only in \(\W{AL}\), giving two.
After a branch it sends at most one for even \(k\). For odd \(k\)
it sends \(1/2+1/Q\) after \(\W J\) and \(1/2+2/Q\) after
\(\W S\). This gives the first two rows of Table~\ref{tab:high}.

At level three, \(\W N\) sends at most three since its parent
is a nonsupport. A final \(\W A\) sends at most four and exceeds
three only if its parent, a stop with two downward steps, sends
more than one. The level-two bounds leave the following candidates,
where \(Q\) refers to the single branch when present.
\[
\begin{array}{c|ccc}
 &\W{ALA}&\W{AJA}&\W{SLA}\\ \hline
\text{even }k&4&2+3/Q&2+2/Q\\
\text{odd }k&4&2+3/Q&5/2+2/Q
\end{array}
\]
The last entry of the even row is at most three.
The two branching types send at most two, using \(p\le3\) at
\(\W J\) and \(p\le2\) at \(\W S\). Both \(\W U\) types send
at most one, using \(A\ge1\) and the same respective inputs.

A final \(\W J\) exceeding \(3/2\) requires \(p>2\), leaving
\(\W{LAJ},\W{JAJ}\). For a final \(\W L\), a branching parent
gives at most \(3/2\). Otherwise the input must again exceed two
to send more than \(3/2\) with two downward steps, since then
\(A\ge3/2\). After \(\W{LA}\) the charge is two. After
\(\W{JA}\) it is \(1+1/Q\) for even \(k\) and \(3/2+1/Q\)
for odd \(k\). If only one downward step is known, the latter
bound becomes \(2+1/Q\). This proves the bounds two and \(5/2\)
for a nonsupport stop with two steps and one step, respectively.

At level four, \(\W N\) sends at most four since its parent
is a nonsupport and sends at most three. The parent of \(\W A\)
has two downward steps and hence sends at most two. At \(\W S\)
the parent is a stop, giving
at most \((5/2+2)/2=9/4\). The two \(\W U\) types send zero
since \(A\ge2\) and the respective inputs are at most four
and \(5/2\).

For \(\W J\) or \(\W L\) to exceed two we need \(p>3\).
Use the three prefixes in the last display. At \(\W J\) the
charges for two exits at every branch are \(5/2,9/4,9/4\)
in the odd case, with the last reduced to two in the even case.
At \(\W L\) the even bound is \(p-2\) when \(p>3\).
For odd \(k\), the three prefixes give at most \(2,5/2,5/2\)
with a child, since the first is branchless. With two steps
the last bound drops to two by (II). Thus only \(\W{ALAJ}\)
and \(\W{AJAL}\) can exceed \(9/4\) with two steps. Raising
the branch denominator to at least three gives at most \(5/3\)
and two, respectively. This proves Table~\ref{tab:high}.

With an empty tail the stop may have no child, but its parent,
if present, has one. The input bounds at depths one through
four are therefore \(0,2,3,4\). At \(\W L\)
subtract at least \(0,0,1,2\) from the input plus one, or
\(0,1,2,3\) in the even case. Neither \(\W U\) type can exceed
this bound. The bounds for \(\W J,\W S\) are unchanged, since
their charges do not use \(A\). This gives \(1,3,3,3\), or
\(1,2,2,5/2\) for even \(k\). A nonempty tail forces a nonroot
stop to be a nonsupport, and two tail vertices give two downward
steps. On a top edge a branch is compulsory. Thus a level-one
stop is \(\W J\), and \(\W{AL}\) is excluded at level two.
These observations give all entries through level four.

For \(i\ge5\) we prove simultaneously the bounds \(i\) for
all vertices and \(i/2\) for stops. At depth five a parent
sends at most four, at most \(5/2\) for a stop. At a
\(\W J\) we thus get \(5/2\), at \(\W S\) at most \(9/4\)
since its parent must be a stop, and at \(\W L\) or either
\(\W U\) at most two since \(A\ge3\). Types \(\W N,\W A\)
give at most \(5,9/2\). For \(i\ge6\) the preceding bounds
\(i-1,(i-1)/2\) give \(i/2,(i+3)/4\) at \(\W J,\W S\),
at most two at \(\W L\), zero at the two \(\W U\) types, and
\(i,(i+3)/2\) at \(\W N,\W A\). This proves the induction.
\end{proof}

We now sum the balances over the ordinary edges.

\begin{lemma}\label{lem:surplus}
If \(h\ge7\), then \(\sum_{xy\in\mathcal N}\rho(xy)\ge m/4\).
\end{lemma}

\begin{proof}
For \(xy\in\mathcal N\), Lemma~\ref{lem:table} bounds \(F(x)+F(y)\)
by \(W=\ell+\delta+\delta'+M(a,\tau)+M(b,\tau')\).
If \(\ell\le1\), then \(W\le h+2\le D-1/2\).
Otherwise both indicators vanish.
For \(h\ge8\), Table~\ref{tab:max} gives
\(
 M(a,\tau)\le (h-\tau)/2+\ind_{\{h-\tau\le4\}} .
\)
Indeed \(a\le h-\tau\). For \(h-\tau\ge5\) the small-depth
entries are at most \(5/2\) for a nonempty tail and at most
three for an empty one. Otherwise \(\tau\ge4\), so use the third
row. If both indicators occur then
\(2h-8\le\ell\le h-1+\varepsilon\), forcing \(h=8\),
\(\varepsilon=1,\ \tau=\tau'=4\). This gives \(W\le13<D=14\).
In all other cases \(W\le h+\ell/2+1\le(3h+1+\varepsilon)/2
\le D-1/2\).

At \(h=7\), maximising \(\tau+M(a,\tau)\) over
\(0\le a\le7-\tau\) before the top restriction gives, for
\(\tau=0,\ldots,7\), respectively,
\(
 7/2,\; 4,\; 9/2,\; 11/2,\; 6,\; 7,\; 7,\; 7 .
\)
To bound a pair fix its smaller index \(i\). Since the list is
nondecreasing, the other index may be replaced by the largest
permitted one. For \(i=0,1,2,3\) the sums at indices \(i,7-i\)
are \(21/2,11,23/2,23/2\). This gives \(W\le23/2\) for \(k=16\).
For \(k=15\) the analogous sums at \(i,6-i\) are
\(21/2,11,21/2,11\). Only
\((1,5),(3,3)\), up to order, can exceed \(21/2\), and both
require equality at eleven by half-integrality. This forces
stop depths \(6,2\) or \(4,4\), respectively, hence a top edge.
The first pair loses \(1/2\) by the last row of Table~\ref{tab:max}.
By Lemma~\ref{lem:table}, in the second pair the balance is
at least \(1/4\) unless both words are \(\W{AJAL}\) or
\(\W{ALAJ}\), with two exits at each \(\W J\). Call the latter
edges tight. They have nonnegative balance.

A tight edge and its two tails form a pure path of length seven.
Its stops \(u,v\) are distinct, since a closed segment must be
a triangle. We claim that on one prefix an ordinary edge leads
from a \(\W J\) to the preceding level. Otherwise all shortest
paths to depth one must follow the two prefixes. By
Lemma~\ref{lem:roots}, they meet at depth one. The common
\(\W A\) has a unique exit, so the second vertex and its type
also coincide. This excludes a mixed pair. Two copies of
\(\W{ALAJ}\) force the same stop, while two copies of
\(\W{AJAL}\) give Figure~\ref{fig:critical}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.06cm,y=.89cm,font=\small,
  vert/.style={circle,fill,inner sep=0pt,minimum size=4pt},
  leaf/.style={circle,draw,fill=white,inner sep=0pt,minimum size=5pt},
  every label/.style={inner sep=2pt},line width=.65pt]
  \draw (0,3.40)--(0,1.70)--(-2.25,1.00)--(-4,0)
        (0,1.70)--(2.25,1.00)--(4,0);
  \draw (0,2.55)--(.80,2.55)
        (-2.25,1.00)--(-3.02,1.57) (2.25,1.00)--(3.02,1.57);
  \draw (-4,0)--(-.58,0) (.58,0)--(4,0);
  \draw[line width=1.6pt,black!50] (-.58,0)--(.58,0);
  \draw[densely dashed] (-4,0)--(-5.16,.76) (4,0)--(5.16,.76);
  \node[vert,label=above:\(r\)] at (0,3.40) {};
  \node[vert,label=left:\(\W A\)] at (0,2.55) {};
  \node[vert,label=below:\(\W J\)] at (0,1.70) {};
  \node[leaf] at (.80,2.55) {};
  \foreach \s in {-1,1}{
    \node[vert,label=above:\(\W A\)] at (\s*2.25,1.00) {};
    \node[leaf] at (\s*3.02,1.57) {};
    \node[vert] at (\s*2.86,0) {};
    \node[vert] at (\s*1.72,0) {};
  }
  \node[vert,label=below:\(u\)] at (-4,0) {};
  \node[vert,label=below:\(v\)] at (4,0) {};
  \node[vert,label=below:\(x\)] at (-.58,0) {};
  \node[vert,label=below:\(y\)] at (.58,0) {};
\end{tikzpicture}
\caption{The two prefixes \(\W{AJAL}\) sharing their depth-two vertex.
The stops \(u,v\) at depth four both have type \(\W L\). Dashed segments
start long paths at the stops, open circles denote leaves, and the
grey edge \(xy\) joins the two tails of length three.}
\label{fig:critical}
\end{figure}

In the figure separation two forces an external \(u\)--\(v\)
path of length \(15+1-7=9\). In \(H\) it must leave each stop
via its cubic support and reach the common \(\W J\), giving
length four. A long path of length nine between the stops would
violate \(L+d(u)+d(v)\le15\). One of length eight leaves only
one edge, to a cubic support, which cannot be a long-path end.
Thus the claimed edge to the preceding level exists. It belongs
to the core since it starts a shortest path from a core vertex.

Pair the tight edge with this ordinary edge. Its deeper end
is a stop sending at most three, and the other has depth at most
three and sends at most four by the level bounds in the proof of
Lemma~\ref{lem:table} (at depth three a final
\(\W A\) receives at most two). Thus its balance is at least four.
Its deeper end has just one other exit, followed only by vertices
with one exit, so it determines the tight edge. Each pair consists
of a level and a nonlevel edge. The pairs are disjoint and every
unpaired edge has balance at least \(1/4\).
\end{proof}

By Lemma~\ref{lem:surplus} and the nonnegativity of \(p_0\)
and the \(\omega_P\),
\(
 \Psi\ge\sum_{xy\in\mathcal N}\rho(xy)\ge m/4.
\)
This gives the required bound on \(m\), independently of \(T\).

\begin{proposition}\label{prop:large}
For every fixed \(k\ge15\) there exist positive constants \(\delta_k\) and
\(M(k)\) such that every \(n\)-vertex \(C_k\)-saturated graph
satisfies \(\Phi(G)\ge-M(k)\). If it has no four parallel pure
paths of length \(k-3\), then \(\Phi(G)\ge \delta_k n-M(k)\).
\end{proposition}

\begin{proof}
Suppose first that \(n>2k\) and \(G\) is reduced. All constants
in \(O_k\) below are independent of \(T\). Each ordinary edge
contributes at most two black paths of length at most \(h\)
to the core, so
\[
 |K\setminus R|\le2hm,\qquad
 p+\Xi=\Psi-Dm+w(K\setminus R)\le\Psi+4hm=O_k(\Psi).
\]
Every vertex of \(U\) is on a terminal chain, whence
\(
 |V(H)|\le |R|+2hm+hp,\qquad e(H)=|V(H)|-|R|+m .
\)
At most \(|V(H)|\) long paths have no multiple end.
For a path with a multiple end,
\(s_P\ge0\). If \(s_P=0\), its length is \(k-3>h+1\), so
Lemma~\ref{lem:detour}(ii) gives an edge of \(H\) between its
ends. At most three such paths use any given edge. Of the paths
with \(s_P>0\), at most \(2p\) have \(c_P>0\), and each remaining
one has \(\xi_P\ge1\). Hence
\(
 |\La|\le |V(H)|+3e(H)+2p+\Xi .
\)
Each path has length at most \(k\), and each leaf is accounted
for at a distinct vertex of \(H\). Indeed a long-path interior
has degree two and cannot support a leaf. Thus for some \(C=C(k)\)
independent of \(T\),
\(
 n+e(G)\le 3|V(H)|+e(H)+2k|\La|\le C(|R|+\Psi).
\)
By Lemma~\ref{lem:roots} and the degree sum,
\(|R|\le2e(G)/T+O_{k,T}(1)\). Fix \(T\ge 2C(2D+11)\)
in terms of \(k\) alone. Then
\[
 (T-2C)|R|\le2C\Psi+O_k(1),\qquad
 (D+5)|R|\le\Psi/2+O_k(1).
\]
Consequently
\(\Phi(G)\ge\Psi-(D+5)|R|\ge\Psi/2-O_k(1)\)
and \(n\le2C\Psi+O_k(1)\). This proves the stronger assertion
with \(\delta_k=1/(4C)\). Increase \(M(k)\) to cover \(n\le2k\)
using \(\Phi(G)\ge-(D+1)n\). For a general graph, repeatedly
apply Lemma~\ref{lem:delete} until no such four paths remain.
Each step decreases the order by \(D\) and preserves \(\Phi\),
so the lower bound \(-M(k)\) follows.
\end{proof}

For a bound uniform in \(k\), we remove long paths before
choosing roots.

\begin{proposition}\label{prop:uniform}
There exists an absolute constant \(M_0>0\) such that every
\(n\)-vertex \(C_k\)-saturated graph \(G\) with \(n\ge k\ge15\)
satisfies \(\Phi(G)\ge-M_0k\).
\end{proposition}

\begin{proof}
Assume first that \(k\ge2184\). Put \(L_0=\lfloor k/2\rfloor+2\)
and let \(\mathcal P\) consist of all pure paths of length at least
\(L_0\) with both ends of degree at least three. Their interiors
are disjoint, and every pure path of length at least \(L_0\) is
contained in one of them. Indeed continuation at degree two is
forced, a leaf end is excluded by Lemma~\ref{lem:leaf}, and a
closed extension by the cycle observation before Lemma~\ref{lem:arms}.
Delete the interiors and all leaves to form \(H_*\). We use this
graph only for counting.

For \(P\in\mathcal P\) with length \(L\) and ends \(u,v\), again
write \(s_P=k-3-L\). Separations two and three on \(P\) force
detours of lengths \(s_P+4,s_P+5\) in \(H_*\). Indeed,
\(k+2-L_0<L_0\), so neither can traverse another deleted path.
If \(P\) shares an end with another member of \(\mathcal P\),
call it multiple. Then Lemma~\ref{lem:arms} gives a detour of
length \(s_P+1\), since \(k+2-2L_0<0\).
All shortest paths between vertices of \(H_*\) stay in \(H_*\),
as any deleted path could be replaced by a shorter detour.

Let \(C\) be the 2-core of \(H_*\), obtained by successively
deleting vertices of degree less than two. It is nonempty. If
there is a deleted path, two detours of different lengths contain
a cycle in their union. Otherwise \(H_*\) has minimum degree at
least two by Lemma~\ref{lem:leaf}. Every component outside \(C\)
is a tree with one attachment edge, since a cycle or a path
between attachments would survive. No simple path between
vertices of \(C\) can make an excursion into such a tree. Thus \(C\) is connected and
has diameter at most \(k-1\). Put \(c=|V(C)|,\ \chi=e(C)-c\ge0\)
and \(U_*=V(H_*)\setminus V(C)\). Deleting a leaf or an attached
tree preserves edges minus vertices, while deleting each path
interior reduces this difference by one. Hence
\(e(G)-n=\chi+|\mathcal P|\). As each interior has weight \(D-s_P\),
\(
\Phi(G)=D\chi+\sum_{P\in\mathcal P}s_P-w(U_*)-w(V(C)).
\)

To choose the roots in \(C\), assign each \(z\in V(C)\) mass
\(\deg_C(z)-2\), giving total mass \(2\chi\).
Put \(\nu=\lceil k/12\rceil\) and choose a maximal set \(Y\) of
vertices pairwise more than \(2\nu\) apart whose radius-\(\nu\)
balls in \(C\) each have mass at least 48. These balls are disjoint,
so \(|Y|\le\chi/24\). Delete the \(2\nu\)-neighbourhood of \(Y\)
from \(C\) to get \(C'\). At each remaining vertex the original
radius-\(\nu\) ball has mass at most 47 by maximality.
Every distance layer \(S_j\) in \(C'\) about that vertex has at
most 49 members for \(1\le j\le\nu\). Indeed
\(|S_1|\le2+\mathrm{mass}(S_0)\) and
\(|S_{j+1}|\le |S_j|+\mathrm{mass}(S_j)\), since each vertex in
\(S_j\), \(j\ge1\), has an edge back. Summing uses mass at most 47.

Let \(h=\lfloor(k-1)/2\rfloor\) and let \(Z\) be the vertices
at distance greater than \(h+2\nu\) from \(Y\) in \(C\).
Shortest paths between them lie in \(C'\), since visiting a
deleted vertex would cost at least \(2(h+1)>k-1\) edges.
Start the root set \(R_*\) with \(Y\). If \(Z\ne\varnothing\),
add one \(z_0\in Z\) and four successive generations, each
consisting of all vertices at distance exactly \(\nu\) in \(C'\)
from a vertex of the preceding generation, also when
\(Y=\varnothing\). A shortest path from \(z_0\) to a vertex
of \(Z\) is covered at every multiple of \(\nu\) up to \(4\nu\)
along it. The remaining distance is less than \(\nu\) or at
most \(k-1-4\nu\le h+2\nu\), since \(k-1-h\le k/2\le6\nu\). Vertices outside \(Z\) were already
covered. Thus, with \(M_1=\sum_{j=0}^4 49^j\),
\[
 1\le r_*:=|R_*|\le\chi/24+M_1,\qquad
 \sigma:=\max_{z\in V(C)}\dist_C(z,R_*)\le 2k/3+2 .
\]

To estimate \(s_P\) from both ends of \(P\), let \(\mathcal X\)
consist of \(R_*\) and the vertices of degree at least three
in \(C\). Write
\(\varrho(z)=\dist_C(z,\mathcal X)\), \(H_i(z)=(\varrho(z)-i)_+\)
and \(b_C=\sum_{z\in\mathcal X}\deg_C(z)\).
The mass bound gives \(|\mathcal X|\le r_*+2\chi\), so
\(b_C=2|\mathcal X|+2\chi\le2r_*+6\chi\).
The components of \(C-\mathcal X\) are paths, since a cycle
there would be a component of \(C\). Each incidence leaving
\(\mathcal X\) reaches at most \(i\) more vertices within \(i\)
steps along such a path. Hence
\[
 |\{z:\varrho(z)\le i\}|\le (i+1/2)b_C .
\]

Project each \(u\in V(H_*)\) to its attachment \(z\) in \(C\)
and let \(d_u\) be the distance to \(z\), taking \(z=u\) in \(C\).
For each \(P\) the two projections \(z,z'\) are distinct, as
otherwise its detour would be unique. Remove the tree portions
of lengths \(d_u,d_v\) from the two detours. At least one of
the two different paths in \(C\) meets \(\mathcal X\), since
outside it there is at most one path. On that path count the
edges up to the first visit to \(\mathcal X\) and those after
the last visit. The portions are edge-disjoint. Consequently
\[
 s_P+5\ge d_u+d_v+\varrho(z)+\varrho(z'),\qquad
 s_P+4\ge d_u+d_v+1 .
\]
The second inequality uses the shorter detour. For multiple
\(P\) the additional detour gives \(s_P\ge d_u+d_v\).
As \((a+b-5)_+\ge(a-5)_++(b-5)_+\) for \(a,b\ge0\), we obtain
\[
 (s_P)_+\ge
 \ind_{\{P\text{ multiple}\}}(d_u+d_v)+H_5(z)+H_5(z').
\]

Let \(\mathcal A\) consist of all endpoint projections. Each
terminal of an attached tree is incident with at least two
members of \(\mathcal P\). Indeed it has only one neighbour in
\(H_*\), cannot be a degree-two support, and once it is a path
end it has degree at least three and cannot support a leaf.
Thus every attachment lies in \(\mathcal A\). Choose two incident
multiple paths at each terminal. Each incidence is used at most
once, even if a path is chosen at both ends. The selected distances
\(d_u\) count each terminal's tree portion twice, contributing
at least \(2|U_*|\) in total since every vertex outside \(C\)
has a terminal below it.

Split each deficit \(-s_P>0\) equally between the two ends.
No end is used twice, as multiple paths have \(s_P\ge0\).
An end in \(U_*\) has \(d_u\ge1\), so \(s_P\ge-2\), and is
not a support. Its share is covered by \(2-w(u)=1\).
An end in \(C\) has \(\varrho\le4\) and receives at most \(3/2\),
since \(s_P\ge-3\). The total cost there is at most
\((3/2)(4+1/2)b_C=27b_C/4\). We conclude that
\[
 \sum_{P\in\mathcal P}s_P
 \ge w(U_*)+\sum_{z\in\mathcal A}H_5(z)-27b_C/4 .
\]

A support in \(C\) outside \(\mathcal X\cup\mathcal A\) is cubic
in \(G\). Its two neighbours in \(C\) are nonsupports of degree
at least three in \(G\) by Lemma~\ref{lem:leaf}, hence belong
to \(\mathcal X\cup\mathcal A\). Count the two incidences at
these neighbours, and for each support in \(\mathcal X\cup\mathcal A\)
count two incidences at itself. They are all distinct. Thus
\(w(V(C))\le c+b_C/2+|\mathcal A|\). Since
\(H_5(z)-1=H_6(z)-\ind_{\{\varrho(z)\le5\}}\), the preceding
estimates and \(27/4+1/2+11/2<13\) give
\[
 \Phi(G)\ge D\chi-c+\sum_{z\in\mathcal A}H_6(z)-13b_C .
\]

To bound \(c-\sum_{z\in\mathcal A}H_6(z)\), choose a shortest-path
forest of \(C\) rooted at \(R_*\). There are
\(e(C)-(c-r_*)=\chi+r_*\) edges outside the forest. Mark both
ends of each such edge, counting incidences separately. Every
nonroot has a mark in its subtree. Indeed a deepest descendant
has no children and degree at least two. Divide one unit from
each nonroot equally among all marks in its subtree.

For a mark, ascend to the first root or vertex whose subtree
has at least two marks. If this takes \(\theta\) steps, the mark
receives one unit at the first \(\theta\) vertices and at most
half from each remaining nonroot ancestor, hence at most
\((\sigma+\theta)/2\). The two ascents for an edge, together
with the edge, form a chain of length \(L=1+\theta+\theta'\),
possibly with coincident ends. Each internal vertex has a single
mark in its subtree. It therefore has either one child and no
mark of its own, or no child and one mark, since each child
has a mark below it. Its degree in \(C\) is two and it lies
outside \(\mathcal X\). The unique mark determines the ascent,
so all these chain interiors are disjoint.

Number positions from 0 to \(L\). Record both ends and each
internal position in \(\mathcal A\). Consecutive recorded
positions have gap at most \(L_0-1\). Otherwise the intervening
vertices lie outside \(\mathcal X\cup\mathcal A\), and each has
another intervening neighbour, excluding supports by the preceding
incidence argument. They have degree two in \(G\), giving a pure
path that should have been removed or a forbidden closed segment.
Choose consecutive records \(i\le L/2<j\). To reach \(\mathcal X\)
from the chain interior one must go through a chain end. Thus
the distances at \(i,j\) are at least \(i,L-j\), respectively.
Giving an end position contribution zero, the interior records
contribute to the sum of \(H_6\) at least
\(
 (i-6)+(L-j-6)\ge \theta+\theta'-L_0-10 .
\)
The two marks receive at most \(\sigma+(\theta+\theta')/2\).
Subtracting half the last lower bound leaves at most
\(\sigma+L_0/2+5\) per edge. The marks receive \(c-r_*\)
in total, and the disjoint interiors use at most half the sum
of \(H_6\). Since \(H_6\ge0\), we obtain
\[
 c-\sum_{z\in\mathcal A}H_6(z)
 \le r_*+(\chi+r_*)(\sigma+L_0/2+5).
\]
Finally \(\sigma+L_0/2+5\le11k/12+8\), so
\[
 \begin{aligned}
 \Phi(G)&\ge(k-4)\chi-r_*-(11k/12+8)(\chi+r_*)-13(6\chi+2r_*)\\
 &=(k/12-90)\chi-(11k/12+35)r_*\\
 &\ge (13k/288-90-35/24)\chi-(11k/12+35)M_1
 \ge -M_1 k .
 \end{aligned}
\]
Indeed the coefficient of \(\chi\) is \(57/8\) at \(k=2184\)
and increases with \(k\), while \(11k/12+35\le k\) in this range.
Since \(\chi\ge0\), this proves the last inequality. For
\(15\le k<2184\) apply Proposition~\ref{prop:large}.
Taking \(M_0=\max\{M_1,\max_{15\le k<2184} M(k)/k\}\)
proves the uniform bound.
\end{proof}

For $k\ge15$, Proposition~\ref{prop:large} gives
$n<(K_0+M(k))/\delta_k$ for every reduced $C_k$-saturated
graph with $\Phi<K_0$. Lemma~\ref{lem:reduce} therefore gives
Theorem~\ref{thm:periodicity} with
\[
 M_k=\max\{2k,\lceil(K_0+M(k))/\delta_k\rceil\}.
\]
For $n\ge k$, Proposition~\ref{prop:uniform} gives
$\sat(n,C_k)-\alpha_k n\ge -M_0 k/D\ge-3M_0/2$.
For $n<k$, connectivity gives $\alpha_k n-\sat(n,C_k)\le1+n/D<3$.
Together with the upper bound in Section~\ref{sec:common}, this proves Theorem~\ref{thm:main} for $k\ge15$ with $C=\max\{3,3M_0/2\}$.

\section{The density gap for \texorpdfstring{$8\le k\le14$}{8 to 14}}\label{sec:roots}

Fix $8\le k\le14$. We obtain the following bound by allocating
the contributions to $\Phi$ among junctions outside a small
exceptional set.

\begin{proposition}\label{th:gap}
With $N=N_k$ as defined below, every reduced $C_k$-saturated graph $G$ of order $n\ge N$ satisfies
\(
                         \Phi(G)\ge \frac{n}{20000k}.
\)
\end{proposition}

Fix a reduced $C_k$-saturated graph $G$. We may assume
$e\le2n$, since otherwise $\Phi>(k-5)n$.
Put
\(
 U=500,\; \eta=\frac{1}{80k^2U},\;\lambda=5(1+k2^{k-2}).
\)
We choose a degree threshold that controls the number of roots
and the neighbourhood of an exceptional set specified later.
Distances to the empty set or between disconnected vertices
are infinite.

\begin{lemma}\label{lem:threshold}
For integers $b\ge0$, $L\ge4$ and real $\zeta>0$, there is an integer $F_b(L,\zeta)$ depending only on these parameters and $\lambda$ such that one can choose an integer $L\le T\le F_b(L,\zeta)$ with the following property. In
\(
 H_T=G-\{v:\deg_G(v)\ge T\},
\)
the closed $b$-neighbourhood of every set of at most $\lambda n/T$ vertices has at most $\zeta n$ vertices.
\end{lemma}
\begin{proof}
Take $T=F_0(L,\zeta)=\max\{L,\lceil\lambda/\zeta\rceil\}$ when $b=0$. For $b>0$ define
\[
 m=\lfloor10/\zeta\rfloor+1,\quad a_1=L,\quad
 a_{i+1}=F_{b-1}(a_i,\zeta/(2a_i))+1,\quad F_b(L,\zeta)=a_{m+1}.
\]
Since $\sum_v(1+\deg_G v)\le5n$ and $m\zeta/2>5$, some interval $[a_i,a_{i+1})$ contributes less than $\zeta n/2$ to this sum. Induction supplies $T$ in this interval such that every allowed initial set has closed $(b-1)$-neighbourhood of size at most $\zeta n/(2a_i)$ in $H_T$. In the next step, each vertex of original degree below $a_i$ contributes at most $a_i$ vertices including itself. All other vertices in this neighbourhood have degrees in the chosen interval. The two contributions total at most $\zeta n$.
\end{proof}

Set
\(
 F=F_{3k}(\lceil5/\eta\rceil,\eta),\; N=N_k=FB(F).
\)
For $n\ge N$, choose $T$ by Lemma~\ref{lem:threshold} with
$b=3k$, $L=\lceil5/\eta\rceil$ and $\zeta=\eta$.
Apply Lemma~\ref{lem:roots} with this $T$, and write $R$ for the
resulting nonempty set of nonleaves, $d$ for depth and $H=G-R$.
Since the degree sum is at most $4n$, at most $4n/T$ vertices
have degree at least $T$. As $TB(T)\le FB(F)\le n$,
\(
 |R|\le4n/T+B(T)\le5n/T\le\eta n.
\)
The neighbourhood bound in Lemma~\ref{lem:threshold} also holds
in $H$, an induced subgraph of $H_T$.

To decompose $G$ into chains, recall from Lemma~\ref{lem:leaf}
that each support has a unique leaf, its nonleaf neighbours
have degree at least three, and adjacent supports have degree
at least four. Temporarily remove all leaves. Call the roots
and the vertices of remaining degree at least three
\emph{junctions}, and denote their set by $J$. All other
remaining vertices have degree two. Since the remaining graph
is connected and contains a root, following these degree-two
vertices partitions its edges uniquely into chains between
junctions. Distinct chains have disjoint interiors. They may
be parallel or return to their initial junction.

A support inside a chain originally had degree three, and its two nonleaf neighbours are junctions. This chain has length two and receives label $\ell=-2$. All other chains have label equal to their length and have internal vertices of degree two in $G$. If a junction has a leaf, all its incident chains have length one.

Consider a nonclosed chain of length $t=|\ell|$ with end
depths $i,j$. At position $a$ from the first end, the depth is
$\min(i+a,j+t-a)$ for $0\le a\le t$. Indeed, every path from
an internal vertex to a root passes through an end, and either
end gives an upper bound. Evaluating at the ends gives
$|i-j|\le t$. The maximum depth is then $\lfloor(i+j+t)/2\rfloor$.
For $\ell=-2$ the attached leaf has depth $\min(i,j)+2$. Thus
\begin{equation}\label{eq:layer}
 |i-j|\le t,\qquad i+j+t\le2h+1,\qquad
 \ell=-2\ \Longrightarrow\ \min(i,j)+2\le h .
\end{equation}
For odd $k$ and $i+j+t=k$, positions $h-i$ and $h-i+1$ both have depth $h$. The first can reach a root in $h$ steps only via the first end, since the other direction needs at least $h+1$ steps. The second is forced in the opposite direction. If one end is a root, the depth-one vertex on that side is internal to the chain and cannot occur on a descending path from the other side. If $i=j=1$, the two depth-one vertices are the distinct ends. Both cases contradict the common depth-one vertex in Lemma~\ref{lem:roots}.

In particular, every nonclosed chain has length at most $k-1$. For even $k$ this follows directly from~\eqref{eq:layer}, and for odd $k$ equality $t=k$ would require two root ends. With both ends nonroots, $t\le q$ for even $k$, and for odd $k$ the only remaining possibility $t=k-2$ would have $i=j=1$, already excluded.

On a closed chain of length $t$ the largest depth is the junction depth plus $\lfloor t/2\rfloor$. Hence $t\le2h+1\le k$. Length $k$ is forbidden. For $4\le t<k$ the junction and the vertex two steps along the chain are nonadjacent, and the only paths between them have lengths $2$ and $t-2$. Thus closed chains are triangles.

Every nonroot junction has at least two nonclosed chains. With none it cannot reach a root. With just one it has a closed triangle, since its remaining degree is at least three. An internal vertex of that triangle and the first vertex after the junction on the unique nonclosed chain are nonadjacent. A path between them must go through the junction and then use the unique exit edge, so it has length two or three, a contradiction.

To express $\Phi$ in terms of these chains, let $b_v$ indicate
whether junction $v$ has a leaf and assign each chain of label
$\ell$ the capacity $c_\ell=q-|\ell|-\ind_{\ell<0}$.
Removing leaves and suppressing chain interiors preserve $e-n$.
The resulting multigraph has one edge per chain, counting a loop
once. Each chain accounts for $|\ell|-1+\ind_{\ell<0}$ vertices
apart from its ends, including any leaf on its interior. Hence
\begin{equation}\label{eq:account}
 \Phi=D(e-n)-n=\sum_{\text{chains }P} c_{\ell(P)}-\sum_{v\in J}(q+b_v).
\end{equation}

\phantomsection\label{sec:chains}
The length bounds imply that every chain of negative capacity
has a root end and length $k-2$ or $k-1$. The label $-2$
itself gives positive capacity $q-3$.
Consider two distinct nonclosed pure chains of lengths $s,t\ge q$
with common end $v$ and other ends $u,w$, possibly equal.
The vertices one and two steps from $v$ on the respective chains
are nonadjacent. A witness must follow each chain to an end.
Using both near ends gives only three edges. Subtracting the two
forced lengths from $k-1$ leaves the following possibilities.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Choice of ends & Forced lengths & Middle endpoints & Middle length\\
\midrule
Both far & $s-1,\ t-2$ & $u,w$ & $k+2-s-t$\\
First far, second near & $s-1,\ 2$ & $u,v$ & $k-2-s$\\
First near, second far & $1,\ t-2$ & $v,w$ & $k-t$\\
\bottomrule
\end{tabular}
\end{center}
In the last row the middle portion cannot enter the interior of the second chain. Its degree-two vertices would force a repeated vertex or a premature visit to the terminal vertex of the witness. Thus the middle portion closes a forbidden cycle with that chain. If $s,t\ge k-2$, the first row gives a negative length and the second a nonpositive length with $u\ne v$. Negative chains therefore form a matching, so their total loss is at most $2|R|$.

When $s=t=q$, the first row gives $8-k$, possible only if $k=8$ and $u=w$, with a zero-length middle portion. In this exceptional case test the vertices two and three steps from $v$. Both near ends give five edges, fewer than seven. Both far ends require a positive two-edge return to the same vertex, and the other two middle lengths are unchanged. Thus the second row always forces a direct edge $uv$. Interchanging the chains also gives $vw$. By reduction, at most three zero-capacity chains have the same ends as any given edge. If there are $p$ positive-capacity chains, at most $3p$ zero-capacity chains have a parallel direct edge, and the other zero-capacity chains form a matching.

\phantomsection\label{sec:rep}
For the local allocation we need two quantities for each root
$r\in R$ and nonroot $x$. Put
\[
\begin{aligned}
 a_r(x)&=\min\{k,\dist_{G-r}(x,R\setminus\{r\})\},\\
 P_r(x)&=\{t\in\{1,\ldots,k-2\}: \text{there is an $x,r$ path of length $t$ in $G$}\}.
\end{aligned}
\]
For each $r$, choose one nonroot representative for every pair
$(a_r,P_r)$ that occurs. Let $Z$ consist of these representatives
and the nonroot ends of the negative-capacity chains.
There are at most $k$ choices for the first entry and $2^{k-2}$
for the second. Since the negative chains form a matching and
each has a root end,
\(
 |Z|\le(k2^{k-2}+1)|R|\le\lambda n/T.
\)
A nonroot junction is \emph{good} if its distance from $Z$ in $H$ is greater than $3k$. By Lemma~\ref{lem:threshold} at most $\eta n$ vertices of $H$ are within $3k$ of $Z$. Including the roots, at most $2\eta n$ junctions are not good.

\begin{lemma}[Comparison at one root]\label{lem:cross}
Suppose $y$ is within distance $2q$ of a good junction in $H$. For every nonroot $x$ and every $r\in R$,
\begin{equation}\label{eq:cross}
 a_r(x)+a_r(y)\ge k\quad\Longrightarrow\quad k-1\in P_r(x)+P_r(y).
\end{equation}
The sum is a sum of sets of integers. We allow $x=y$ and do not require the two paths to be internally disjoint.
\end{lemma}

\begin{proof}
Fix $r$ and replace $x$ by its representative $x'$ at $r$. Since $x'\in Z$, we have $\dist_H(x',y)>3k-2q=k+6$. Thus $x'$ and $y$ are distinct and nonadjacent in $G$, and any witness between them meets a root. If it avoids $r$, the two portions from the ends to the first and last roots are edge-disjoint, even when the two roots coincide. Their lengths sum to at least $a_r(x')+a_r(y)\ge k$, a contradiction. Splitting at $r$ gives two lengths between $1$ and $k-2$. Now use $P_r(x')=P_r(x)$. This last substitution preserves lengths only.
\end{proof}

We call an incidence of a nonclosed chain at a junction $v$
an \emph{arm}. Record it as $(\ell,j)$, where $j$ is the depth
of the opposite end, and give it score $|\ell|+j$.
At each good junction choose the four arms of least score,
or all arms if there are fewer than four. Break ties arbitrarily
and fix the choices. The minimum score is $d(v)$, since a
shortest path to a root starts with an entire nonclosed chain.
If there are just two arms, also choose one closed triangle.
A chain is \emph{used} if chosen at least once. Each good
junction chooses at most four chains. Every used chain has
nonnegative capacity, since the nonroot ends of negative
chains lie in $Z$.

\begin{lemma}[Local allocation]\label{lem:local}
The capacities of the used chains can be allocated to the good junctions choosing them so that every such junction $v$ receives at least $q+b_v+1/U$ and no chain pays more than its capacity.
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{th:gap} assuming Lemma~\ref{lem:local}]
Put $z=|J|$. Let $b_0$ count the junctions that are not good
and $u$ the unused positive chains. Since each good junction
chooses at most four chains, $p\le4z+u$. By the
\hyperref[sec:chains]{bounds above}, at most $3p$ zero-capacity
chains have a parallel direct edge. The other zero-capacity
chains and the negative chains each form a matching on $J$,
giving at most $4p+2z$ chains in total. Each contributes at most
$k$ vertices apart from its ends, including any leaf on its
interior. Hence
\[
 n\le2z+k(4p+2z)\le(18k+2)z+4ku\le20k(z+u).
\]
Each unused positive chain contributes at least one unit. Using~\eqref{eq:account} and the bounds on $b_0$ and $|R|$, we get
\[
\begin{aligned}
 \Phi&\ge(z-b_0)/U+u-(q+1)b_0-2|R|\\
 &\ge n/(20kU)-2(q+2+1/U)\eta n\\
 &\ge n/(20kU)-2k\eta n=n/(40kU)=n/(20000k),
\end{aligned}
\]
where $q+2+1/U<k$.
\end{proof}

\phantomsection\label{sec:patterns}
The allocation in Lemma~\ref{lem:local} depends on the types
of the good junctions choosing each chain. Our enumeration
must include every realisable configuration but may include
others.

The type of a good junction is $A=(i,b,E)$, where $i$ is its
depth, $b$ its leaf indicator and $E$ the multiset of chosen
arms. We enumerate the types satisfying
\[
 1\le i\le h,\quad b\in\{0,1\},\quad 2\le |E|\le4,\quad
 \min_{(\ell,j)\in E}(|\ell|+j)=i .
\]
Each arm has $\ell\in\{-2,1,\ldots,q\}$ and $0\le j\le h$, and satisfies~\eqref{eq:layer} and the odd-cycle exclusions that follow it. The label bound follows from nonnegative capacity. When $|E|=2$ we require $i<h$ and $b=0$, since the chosen triangle has its other vertices at depth $i+1$ and a support has only chains of length one. If $b=1$, require $i<h$ and all labels equal to one.

For fixed $i,b$ and an admissible number $m$ of arms, let $a$
be the number of available arm records, of which $p$ have score
$i$. The number of types is
\[
 \binom{a+m-1}{m}-\binom{a-p+m-1}{m}.
\]
The second term counts multisets with no arm starting a
shortest path to a root.

Fix the type of an initial good junction, called the centre.
A \emph{prescribed link} records the label of a chain chosen
by both the centre and another good junction, together with the
type of that junction. We prescribe at most four distinct chains.
Their other ends, also called centres, need not be distinct.
Each centre retains its full type, including all choices outside
the prescribed links.

For each list of prescribed links, we construct all possible
displayed graphs $Q$, called completions, as follows.
\begin{enumerate}[label=(\roman*)]
\item Partition the far-end positions of the links according to equality of the corresponding vertices. Each block must have a common type, but distinct blocks may have the same type. Make one new centre per block. Remove an arm record at each end of every prescribed chain, rejecting a partition if a required multiplicity is unavailable.
\item Take an unprocessed record $(\ell,j)$ at a centre $u$. Try every endpoint $v\ne u$ of depth $j$ in the following ways.
\begin{itemize}
\item If $v$ is a centre that also chooses the chain, remove one reverse record $(\ell,d(u))$ there.
\item If $v$ is a centre that does not choose the chain, it must have chosen four arms. The score $|\ell|+d(u)$ at $v$ must be at least the fourth chosen score. Equality is allowed.
\item The endpoint can also be a previously introduced or a fresh \emph{boundary junction}. These are all displayed junctions other than the centres, including every displayed root. No other choices are prescribed at a boundary junction.
\end{itemize}
Continue until no records remain.
\item Expand every chain with fresh internal vertices using the depth formula preceding~\eqref{eq:layer}. Supply the leaves specified by the labels and types and one triangle at each centre with two arms. Reject a repeated direct edge, a chain longer than one incident with a centre having a leaf, a depth greater than $h$, or a $C_k$ in $Q$. Parallel longer chains remain possible.
\end{enumerate}

Every actual configuration occurs in this enumeration.
Partition the prescribed endpoints by their identities and
read each successive arm from the graph. A chain chosen at
both centres consumes both records on its first occurrence.
Records with the same label and opposite depth are interchangeable.
If the other centre did not choose the chain, the weak score
inequality holds. Each junction outside the centres is introduced
on its first visit and reused thereafter. These choices reproduce
the configuration. Only the displayed edges are required, so
$Q$ need not be induced.

Every additional centre is reached from the initial one by a prescribed chain of length at most $q$, with no root on it. A further selected arm reaches any of its nonroot vertices within $q$ more steps. On a chain to a root we stop before that root. A leaf at the midpoint of a chain of label $-2$ is two steps from an end, and leaves and triangle vertices at centres are one step away. Thus every displayed nonroot is within $2q$ of the initial centre \emph{in $H$}. Lemma~\ref{lem:cross} applies to any two displayed nonroots.

To record paths with displayed ends, call the boundary junctions
and the centres with four chosen arms \emph{open}.
For each open vertex $v$, put
\[
 s(v)=
 \begin{cases}
 d(v),& v\text{ a boundary junction},\\
 \max_{(\ell,j)\in E_v}(|\ell|+j),& v\text{ a centre with four chosen arms}.
 \end{cases}
\]
Cut a path in $G$ with displayed ends at \emph{every} displayed
vertex. Retain each edge of $Q$ as a unit step and record every
other piece as a \emph{jump} with its length and endpoints.
A jump has no displayed internal vertex. It may have length
one, and consecutive jumps are allowed.

Internal chain vertices, displayed leaves and internal triangle vertices have no unknown exits. A centre with fewer than four arms has displayed all its nonclosed chains and its own leaf if present. An omitted closed triangle could only lead back to the same centre, which is impossible on a path with distinct displayed ends. Thus both ends $x,y$ of a jump are open. Its length $L$ satisfies
\begin{equation}\label{eq:jump}
 L\ge\max\{1,\ s(x)-d(y),\ s(y)-d(x)\}.
\end{equation}
Indeed, at a four-arm centre $x$ an unknown first edge must start an unchosen nonclosed chain. The jump must traverse this entire chain, since no interior vertex of an undisplayed chain is displayed, and an attached leaf cannot lead to $y$. If the chain has length $t$ and other end $w$, then
\[
 L\ge t+|d(w)-d(y)|\ge t+d(w)-d(y)\ge s(x)-d(y).
\]
At a boundary junction the depth difference suffices. Reverse the jump to obtain the other bound. Displayed edges are retained separately, regardless of the score bound for unchosen chains.

Enumerate routes of length at most $k-1$ consisting of displayed
edges and jumps satisfying~\eqref{eq:jump}, with no repeated
displayed vertex. An endpoint may be any displayed vertex,
including a leaf or an internal vertex of a chain.
To exclude routes that force a $C_k$, consider any two junctions
$u,v$ on a route. Let $t$ be the length of the segment between
them and $I$ the set of displayed vertices strictly inside it.
For \emph{every} $u$--$v$ path $P$ of length $k-t$ in $Q$, require
\[
 I\cap\bigl(V(P)\setminus\{u,v\}\bigr)\ne\varnothing .
\]
If a path in $G$ failed this test, its segment would be internally
disjoint from $P$, since jump interiors contain no displayed
vertices. Their union would contain a $C_k$, even in the presence
of chords. For a single jump $I=\varnothing$, so any complementary
path rules it out. The test also applies across several jumps,
as illustrated in Supplementary Material~S1.

Thus every path of length at most $k-1$ between displayed vertices
yields a retained route of the same length. Ignoring possible
intersections between jump interiors can only add routes.

We apply three tests to each completion. First, for odd $k$,
we check whether shortest paths can share a vertex at depth one as in Lemma~\ref{lem:roots}.
Process the displayed nonroots in increasing order of depth.
At depth one put $H_u=\{u\}$. At greater depth take the union of $H_v$ over displayed $v$ with $0<d(v)<d(u)$ reachable in one displayed edge or a permitted single jump of length $d(u)-d(v)$. If $u$ is open, also insert a common symbol $\ast$ for an undisplayed depth-one vertex.

A shortest path to the roots decreases depth by one at every step. Thus the length between consecutive recorded vertices is their depth difference. If the depth-one vertex is displayed, it is propagated back along the recorded path. Otherwise the last displayed vertex before reaching it is open and has depth greater than one, so $\ast$ is propagated back. Identifying all hidden depth-one vertices with one symbol cannot destroy a real intersection. Require $H_u\ne\varnothing$ at every positive depth and $H_u\cap H_v\ne\varnothing$ on every edge $uv$ of $Q$ with $d(u)=d(v)=h$.

Second, consider two distinct displayed vertices, at least one
of which is not a boundary junction. If neither a displayed edge
nor a permitted jump of length one joins them, they are nonadjacent
in $G$. Saturation then gives a retained route of length $k-1$
between them. Omitting pairs of boundary junctions only weakens
the test.

Finally, we apply Lemma~\ref{lem:cross} at each displayed root
$r$. For each displayed nonroot $x$, compute
\[
 A_r(x)=\min\Bigl(\{k\}\cup
 \{\dist_{Q-r}(x,v)+s(v):v\ne r\text{ open}\}\Bigr).
\]
We claim that $A_r(x)\le a_r(x)$. This is immediate if $a_r(x)=k$. Otherwise take a shortest path from $x$ to another root in $G-r$. If it lies in $Q$, its terminal root is open with $s=0$. In the remaining case take the vertex $v$ immediately before the \emph{first undisplayed edge}, even if the other endpoint of that edge is displayed. The prefix lies in $Q-r$ and has length at least $\dist_{Q-r}(x,v)$. The vertex $v$ is open. At a boundary junction the remaining length is at least $d(v)$. At a four-arm centre the path first traverses a whole unchosen chain and then has to reach a root from its far end. This costs at least the score of the arm, hence at least $s(v)$. This proves the claim.

Let $\widehat P_r(x)$ consist of the retained route lengths from $x$ to $r$ between $1$ and $k-2$. We have $P_r(x)\subseteq\widehat P_r(x)$. Lemma~\ref{lem:cross} therefore implies
\[
 A_r(x)+A_r(y)\ge k
 \quad\Longrightarrow\quad k-1\in\widehat P_r(x)+\widehat P_r(y)
\]
for all displayed nonroots $x,y$, \emph{including $x=y$}. The two routes are sought independently. Since $2h<k$, the premise
forces at least one of $A_r(x),A_r(y)$ to exceed $h$. By symmetry
we may take $A_r(x)>h$, as in Appendix~A of Supplementary Material~S1.

If a graph realises the prescribed links, the
\hyperref[sec:patterns]{enumeration} includes a completion
passing all applicable tests. Thus failure of every completion
rules out the links. A surviving completion need not be realisable,
since different queries may require incompatible hidden paths.

For the allocation in Lemma~\ref{lem:local}, the certificates
use integer multiples of $1/U$. Write $\gamma_\ell=Uc_\ell$. A used chain pays zero at an end that did not choose it. A chosen closed triangle pays $U(k-6)$ once. An arm ending at a root pays $\gamma_\ell$ in full, even if its displayed entry is zero. Otherwise use the default price $P(i,\ell,j)$, zero when absent. A \emph{special row} specifies a type and overrides all its nonroot prices, with equal prices for repeated arm records. The default array $P$ has three arguments and is distinct from the path-length sets $P_r$.

A deduction can apply only when both ends are good and both choose the chain. An entry $(a,\ell,c,x)$ deducts $x$ at the end of special type $a$ when the other end has special type $c$. Look up the reverse direction separately, using zero for missing entries. For $a=c$ apply the rule once at each end. Parallel chains are treated separately.

\begin{proof}[Proof of Lemma~\ref{lem:local}]
We first check the capacities. A root arm and a chosen triangle
pay their exact capacities. For all other arms the prescribed prices lie in $[0,\gamma_\ell]$, repeated arms have equal prices, and deductions never exceed the corresponding prices. Thus a chain chosen once cannot overpay. On a chain chosen twice let $p,p'$ be the two prices and $x,x'$ the two deductions. The required inequality is
\[
                  p+p'-x-x'\le\gamma_\ell.
\]
When either price is the default the tables already give $p+p'\le\gamma_\ell$ for every pair of reverse records $(i,\ell,j),(j,\ell,i)$. A violation for two special types prescribes a single link between them. We count each unordered pair of
types once for each offending label, allowing the two types to
coincide. It suffices to exclude all completions of that link.

To check the income at each good junction, let $m$ be the
initial income of its type minus $U(q+b)$. If $m\le0$, the type itself must be excluded. Otherwise the required strict surplus fails exactly when the deductions sum to $z\ge m$. For each arm occurrence we take either no deduction or one
matching its label and opposite depth. We form all resulting
multisets of links, retaining repetitions within each multiset.
The same deduction may thus occur on several arms. Every failure contains an inclusion-minimal multiset satisfying
\[
 z\ge m,\qquad z-x<m\quad\text{for every occurrence of a deduction }x.
\]
A realisation of all the links would realise any sublist,
with the full types and choices at the retained centres unchanged.
We therefore try sublists of one, two and then three links,
stopping at the first for which every completion fails.
If no such sublist exists, the certificate fails. This procedure
includes all minimal multisets of size four.

Table~\ref{tab:allocation} gives the counts for the seven
certificates in Appendix~B of Supplementary Material~S1.
The algorithm in Appendix~A of S1 checks all special types, prices,
reverse records and deductions as above. It excludes all
$10\,019$ insufficient types and $9\,294$ overpaying pairs.
The $298$ minimal multisets have sizes two, three and four with
multiplicities $184$, $112$ and $2$, respectively. Two links
suffice to exclude $273$ multisets, including both four-term
multisets in row~197 for $k=9$. Three links suffice for the other
$25$. Thus all $19\,611$ obstructions are excluded. No used chain
exceeds its capacity, and each good junction has a surplus of at
least one integer unit, or $1/U$ in the original units.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Verification of the allocation. The columns Single, Pair and Minimal
count insufficient types, overpaying pairs and minimal multisets of deductions.
The last column counts calls to \proc{Test} in the reference implementation.}
\label{tab:allocation}
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrr@{}}
\toprule
$k$ & Types & Special & Deductions & Single & Pair & Minimal & Calls\\
\midrule
8  & 4\,250 & 27 & 4 & 411 & 62 & 2 & 1\,647\\
9  &20\,385 &259 &115&1\,748&4\,178&141&34\,249\\
10 &23\,514 &18 &3 &667 &35 &1 &2\,028\\
11 &79\,684 &210&53&1\,865&2\,526&65&20\,250\\
12 &87\,943 &17&3&1\,019&32&1&2\,738\\
13 &248\,082 &205&69&2\,833&2\,429&87&21\,781\\
14 &266\,891 &17&3&1\,476&32&1&3\,669\\
\midrule
Total &730\,749&753&250&10\,019&9\,294&298&86\,362\\
\bottomrule
\end{tabular*}
\end{table}

For example, let $k=9$ and suppose that a good junction $x$
of depth two has chosen arms $(-2,0),(-2,3),(-2,4)$.
Its initial income is $1500+727+299=2526$, below the required $3001$.
The diagonal case of Lemma~\ref{lem:cross} excludes this type.
Let $xsr$ be the first chain, with root $r$ and leaf $f$ at $s$.
A path from $f$ to a root either uses $fsr$ or starts with $fsx$
and traverses a two-edge chain to depth three or four. The latter
requires at least $2+2+3=7$ edges in all. Thus $a_r(f)\ge7$ and
$P_r(f)\subseteq\{2,7\}$. Since $\dist_H(x,f)=2$, applying
Lemma~\ref{lem:cross} to $(f,f)$ gives $8\in P_r(f)+P_r(f)$,
a contradiction.

For $8\le k\le14$, Proposition~\ref{th:gap} gives the hypothesis
of Lemma~\ref{lem:reduce} with $M_k=\max\{2k,N_k,20000kK_0\}$.
This proves Theorem~\ref{thm:periodicity} for the remaining seven
lengths. Taking
\(
 C=\max\{3,3M_0/2,\max_{8\le j\le14}\alpha_j M_j\}
\)
also completes the proof of Theorem~\ref{thm:main}.

\section{A counterexample for seven-cycles}\label{sec:counter}

For $k=7$ we disprove the estimate $\sat(n,C_7)=4n/3+O(1)$
in Kim's Problem~4~\cite{Kim}. We construct a $C_7$-saturated
graph with a root $r$ such that every $v\ne r$ has a five-edge
path to $r$ and, if $vr$ is missing, a three-edge path as well.
Identifying the roots of any number of copies preserves
saturation. Indeed, every cycle stays in one copy, and each
nonedge between copies has a six-edge witness through $r$,
of lengths $1+5$ if either end is adjacent to $r$ and $3+3$
otherwise.

We use three copies of the following attachment.
Start with an edge $pp'$ and a disjoint cycle
$y_0z_0y_1z_1\cdots y_5z_5y_0$ with indices modulo six.
Attach a leaf $w_i$ to each $z_i$ and join each $y_i$ to its terminal, $p$ for even $i$ and $p'$ for odd $i$. Call all vertices except $p,p'$ internal. The parity of $y_i$ is that of $i$. Deleting either terminal leaves a bipartite graph, with the
$y_i$ and the leaves in one part. Hence any cycle using at most
one terminal is even. Every $p,p'$ path other than the edge has length $4,8$ or $12$, since the cycle segment joins indices of opposite parity. Two such paths have total length at least eight, and none makes a seven-cycle with $pp'$.

To find six-edge witnesses within the attachment, note that
one, three or five steps from $z_i$ in opposite directions along
the cycle lead to $y$-vertices of opposite parities.
\begin{itemize}
\item To reach the opposite terminal from $y_i$ take four cycle edges and use both terminals. From $z_i$ take five cycle edges and one terminal edge. From $w_i$ go to $z_i$, take three cycle edges and use both terminals.
\item For two $y$'s of the same parity advance both indices by one and join the new vertices through their common terminal. For opposite parities go via the two terminals, joining them through a consecutive pair of indices avoiding both given indices. At most four of the six pairs are forbidden.
\item For $z_i y_j$ take the $y$-neighbour of $z_i$ of parity $j$, go through both terminals to $y_{j\pm1}$ and finish along the cycle. The last two edges avoid $z_i$ by nonadjacency. For $w_i y_j$ go via $z_i$ to its $y$-neighbour of parity opposite to $j$, then through the common terminal to a \emph{different} $y_{j\pm1}$ and along the cycle to $y_j$. This choice prevents revisiting $z_i$.
\item For $i\ne j$ join $w_i,w_j$ via distinct $y$-neighbours of $z_i,z_j$ of the same parity and their terminal. If $z_i,z_j$ share a neighbour take the other two. For $w_i,z_j$ use opposite parities and both terminals. For $z_i,z_j$ go three cycle edges to one of $y_{i-1},y_{i+2}$ not adjacent to $z_j$ (their indices differ by three). This avoids $z_j$. Continue through the terminal to the same-parity neighbour of $z_j$ and then to $z_j$. The first $y$ visited had the opposite parity.
\end{itemize}

Each internal vertex reaches $p$ in five edges. An even $y$ takes four cycle edges and one terminal edge. An odd $y$ goes to $p'$ and uses a four-edge path to $p$ through a consecutive pair avoiding its index. From $z_i$ take three cycle edges and use both terminals. From $w_i$ go to $z_i$, take three cycle edges and finish at $p$. By symmetry the same holds for $p'$. An odd $y$ and a leaf also reach $p$ in three edges through an even $y$, avoiding $p'$. From $z_i$ use an odd $y$ and $p'$ for three edges, or one or three cycle edges followed by a terminal edge for two or four edges avoiding $p'$.

The central graph has vertices $r,x$ and $a_i,s_i,f_i$
$(1\le i\le3)$, with edges $xa_1$ and $ra_i,a_i s_i,s_i x,s_i f_i$.
On each $ra_i$ put a fresh attachment with $p=r$ and $p'=a_i$.
In the central graph the only cycle avoiding $r$ is $xa_1s_1x$. Cycles through $r$ there use two branches to $x$ of length two or three each. A seven-cycle meeting an attachment internally and also leaving it would require a four-edge internal crossing and a three-edge return. Another crossing takes at least four edges, as does any return through a different $a_j$ in the central graph.

The table gives witnesses for the central nonedges. Write $r\leadsto a_j$ for $r y_0 z_0 y_1 a_j$ in attachment $j$. Choose $\ell\notin\{i,j\}$ and take $i\ne j$ whenever both occur, except for $a_i,f_j$.
\begin{center}\small
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}ll@{\qquad}ll@{}}
\toprule
Pair & Witness & Pair & Witness\\
\midrule
$r,x$ & $r\leadsto a_1s_1x$ & $a_i,s_j$ & $a_i r\leadsto a_j s_j$\\
$r,s_i$ & $r\leadsto a_1xs_i$ & $a_i,f_j$ (all) & $a_i r a_\ell s_\ell x s_j f_j$\\
$r,f_i$ & $r\leadsto a_i s_i f_i$ & $s_i,s_j$ & $s_i a_i r a_\ell s_\ell x s_j$\\
$x,a_j$ ($j\ne1$) & $x a_1 r\leadsto a_j$ & $s_i,f_j$ ($j\ne1$) & $s_i x a_1 r a_j s_j f_j$\\
$x,f_i$ & $x s_j a_j r a_i s_i f_i$ & $s_i,f_1$ ($i\ne1$) & $s_i a_i r a_1 x s_1 f_1$\\
$a_i,a_j$ & $a_i r a_\ell s_\ell x s_j a_j$ & $f_i,f_j$ & $f_i s_i a_i r a_j s_j f_j$\\
\bottomrule
\end{tabular*}
\end{center}

Distinct attachments meet only at $r$, so the $1+5$ or $3+3$
argument applies to their internal vertices. From an internal
vertex of attachment $i$, reach $a_j$ for $j\ne i$ in five
steps to $r$ followed by $ra_j$. For targets $x,s_j,f_j$, we
allow $j=i$.
An odd $y$ or a leaf takes three edges to $r$ avoiding $a_i$, then $ra_1s_1x$, $ra_1xs_j$ or $ra_js_jf_j$, respectively.
A $z$ takes four edges to $r$ avoiding $a_i$, then $ra_1x$ or $ra_js_j$. For $f_j$ take two to $r$ avoiding $a_i$, then $ra_1xs_jf_j$.
An even $y$ reaches $f_j$ by going to $r$ and following $r a_\ell s_\ell x s_j f_j$ with $\ell\ne j$. For $s_i$, or $x$ if $i=1$, take five edges to $a_i$ and one more. For $s_j$ with $j\ne i$, or $x$ if $i\ne1$, take two cycle edges to an odd $y$, go via $a_i$ to $r$ and finish along $ra_js_j$ or $ra_1x$, avoiding a second visit to $a_i$.

Finally, the three-edge paths from $r$ to $x,s_i,f_i$ are
$ra_1s_1x$, $ra_1xs_i$ and $ra_is_if_i$, respectively.
For $j\ne i$, the five-edge paths to $a_i,x,s_i,f_i$ are
$ra_js_jxs_i a_i$, $r\leadsto a_1x$, $r\leadsto a_i s_i$
and $ra_js_jxs_i f_i$. This verifies the required properties.
Each attachment adds 18 vertices and 24 edges, giving
$11+3\cdot18=65$ vertices and $13+3\cdot24=85$ edges.
Identifying the roots of $t\ge1$ copies gives $64t+1$ vertices
and $85t$ edges, so
\[
 \frac43(64t+1)-\sat(64t+1,C_7)
 \ \ge\ \frac43(64t+1)-85t
 =\frac{t+4}{3}\longrightarrow\infty .
\]

\section*{Funding}
\addcontentsline{toc}{section}{Funding}
This research did not receive any specific grant from funding agencies
in the public, commercial, or not-for-profit sectors.

\section*{Declaration of competing interest}
\addcontentsline{toc}{section}{Declaration of competing interest}
The authors declare that they have no competing interests.

\section*{Data availability}
\addcontentsline{toc}{section}{Data availability}
Supplementary Material~S1 provides the integer certificates for
cycles of lengths eight to fourteen and the files needed to
reproduce the verification. The archive contains the pseudocode,
the seven tables in \LaTeX{} and JSON, two Python implementations,
their expected outputs, file checksums and instructions. No external data or solver is needed to check
the certificates. The arguments in Sections~\ref{sec:long}
and~\ref{sec:counter} require no computer verification.

\section*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
\addcontentsline{toc}{section}{Declaration of generative AI use}
The authors used OpenAI's Codex to assist with developing and checking mathematical arguments, searching for the seven-cycle construction and checking finite instances, constructing and testing integer certificates, writing and running verification code, checking references, translating a Chinese draft and editing the English and \LaTeX{} text. The authors take responsibility for the mathematical claims, the code and the manuscript.

\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\small
\setlength{\bibsep}{3pt plus 1pt minus 1pt}

\endgroup

\end{document}